\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\roman*)}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Cp}{C^{\mathrm{pack}}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\onto}{onto}
\DeclareMathOperator{\diag}{diag}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}

\newcommand{\newdoi}{\href{https://doi.org/10.5281/zenodo.25393045}{10.5281/zenodo.25393045}}

\title{Arithmetic Tensor Geometry: A Sharp Local--Global Principle\\ for Integral Restrictions of Diagonal Tensors}
\author{Fahad Alasmari\\ \normalsize Independent researcher}
\date{December 2026\\[2pt] \small Version 2, a revision of \href{https://doi.org/10.5281/zenodo.24992334}{10.5281/zenodo.24992334}\\ \small DOI of this version: \newdoi}

\begin{document}
\maketitle

\begin{abstract}
For tensors $S,T$ of order $d$ over $\ZZ$, let $C_n(S,T)$ be the least number of direct-sum copies of $S^{\otimes n}$ that restrict to $T^{\otimes n}$ by integer linear maps on the legs. The growth rate of $C_n$ for diagonal tensors is known; we study its exact value, and the local--global behaviour of single integral restrictions. Our main result is a sharp local--global principle: if $d\ge3$, $r\ge2$ and $m\ge(d-1)(r-1)+1$, a diagonal tensor of order $d$ with nonzero integer weights $a_1,\dots,a_m$ restricts over $\ZZ$ to the diagonal tensor with integer weights $b_1,\dots,b_r$ if and only if it does so over $\ZZ_{(p)}$ for every prime $p$, and this holds if and only if for every $p$ the $b_i$ can be assigned distinct $a_j$ of no larger $p$-adic valuation. The bound on $m$ is sharp: for all $d\ge3$ and $r\ge2$ the principle fails for some weights with $m=(d-1)(r-1)$. This improves the sufficient condition $m\ge(d-1)(r-1)+2$ of the first version of this paper and determines the least admissible size for $d\ge3$ and $r\ge2$, $m_0(d,r)=(d-1)(r-1)+1$, which was posed there as an open problem. The proof combines Lagrange interpolation at two sets of integer nodes, a local construction at each prime that handles cycles of the valuation matching, gluing by the Chinese remainder theorem, and an integral lift based on a moment identity. The main theorem, its sharpness and the value of $m_0(d,r)$ have been formalised in Lean~4 with Mathlib.

For $S=D(a_1,\dots,a_k)$ with pairwise coprime $a_j>1$ and the unit tensor $U_k$ of size $k$, we show $C_n(S,U_k)=\ceil{(k/(k-1))^n}$ for all $k\ge2$, $n\ge1$ when $d=3$, and in every order $d\ge 4$ whenever $(k/(k-1))^n>d-2$. We compare this with the natural routing construction, in which disjoint groups of source terms are combined by B\'ezout's identity. Routing attains the same value for each fixed $k$ and all large $n$, and for $k\in\{3,4,5\}$ and all $n$. However, we characterise exactly when two copies suffice for routing, and show that they fail to suffice for infinitely many pairs $(k,n)$ with $(k/(k-1))^n<2$, the smallest $k$ being $51$, with $n=35$. Hence general integral restrictions are strictly more powerful than routing. Finally, for coprime $a,b>1$ and $d\ge3$ we show that $D(a,b)^{\otimes n}$ restricts to $D(1,ab)^{\otimes n}$ over every localisation $\ZZ_{(p)}$ but never over $\ZZ$, and that exactly two copies are needed for every~$n$. The results were obtained within MATEES (Math Exclusion Engine), the author's mathematical research framework.
\end{abstract}

\section{Introduction}

A tensor $S$ \emph{restricts} to a tensor $T$ of the same order if $T$ is obtained from $S$ by applying a linear map to each leg. Over a field, all diagonal tensors with the same number of nonzero entries are equivalent. Over $\ZZ$ they are not, because a weight that is not $\pm1$ cannot be scaled away. This paper asks when one integral diagonal tensor restricts to another, and how many copies of a power of one integral diagonal tensor are needed to produce the same power of another.

Fix an order $d\ge2$. For $a_1,\dots,a_k\in\ZZ$ write
\[
  D(a_1,\dots,a_k)=\sum_{j=1}^k a_j\,e_j^{\otimes d}\in(\ZZ^k)^{\otimes d},\qquad U_k=D(1,\dots,1).
\]
For a commutative ring $R$ we write $S\to_R T$ if there are matrices $M^{(1)},\dots,M^{(d)}$ over $R$ with $(M^{(1)}\otimes\dots\otimes M^{(d)})S=T$. Let $S^{\otimes n}$ be the $n$-th Kronecker power and $S^{\oplus c}$ the direct sum of $c$ copies. The \emph{copy complexity} is
\[
  C_n(S,T)=\min\bigl\{c\ge1:(S^{\otimes n})^{\oplus c}\to_\ZZ T^{\otimes n}\bigr\}.
\]
This is the copy cost $c_\ZZ(n;T\mid S)$ of Sheshadri \cite[Def.~2.2]{Sheshadri}, who determined its exponential growth rate for diagonal tensors over an arbitrary ring \cite[Prop.~3.5]{Sheshadri}, provided the source is \emph{positive}, that is, restricts to the scalar tensor $1$; for a diagonal source this means that its weights generate the unit ideal. For pairwise coprime $a_j>1$ the source $D(a_1,\dots,a_k)$ is positive, and the formula gives $\lim_n C_n(D(a_1,\dots,a_k),U_k)^{1/n}=k/(k-1)$. The rate leaves the values at finite $n$ undetermined, and these are our second subject.

\subsection*{What is new in this version}

The first version of this paper \cite{AlasmariV1} proved the local--global principle below under the condition $m\ge(d-1)(r-1)+2$, and asked for the least size $m_0(d,r)$ for which it holds \cite[Problem~8.2]{AlasmariV1}. This version proves the principle for $d\ge3$, $r\ge2$ and $m\ge(d-1)(r-1)+1$ (Theorem~\ref{thm:main}, Section~\ref{sec:main}), shows that this is optimal (Theorem~\ref{thm:sharp}, Section~\ref{sec:sharp}), and so determines $m_0(d,r)=(d-1)(r-1)+1$ (Corollary~\ref{cor:m0}). It also answers the sample question of \cite[Problem~8.2]{AlasmariV1} (Example~\ref{ex:order4}), and reports a formalisation of the main theorem and its sharpness in Lean~4 (Section~\ref{sec:lean}). The other results of the first version are unchanged; their statements and proofs are kept, with updated cross-references. The interpolation argument of the first version is kept in Section~\ref{sec:interp}, since it also covers order $d=2$.

\subsection*{Results}

The main result concerns a single diagonal tensor. We write $v_p$ for the $p$-adic valuation, with $v_p(0)=\infty$, and $\ZZ_{(p)}$ for the localisation of $\ZZ$ at~$p$.

\begin{theorem}[Sharp local--global principle]\label{thm:main}
Let $d\ge3$ and $r\ge2$, let $a_1,\dots,a_m$ be nonzero integers and $b_1,\dots,b_r$ arbitrary integers, and suppose that
\begin{equation}\label{eq:sharpsize}
  m\ge(d-1)(r-1)+1 .
\end{equation}
The following are equivalent, for tensors of order $d$.
\begin{enumerate}
  \item\label{g:Z} $D(a_1,\dots,a_m)\to_\ZZ D(b_1,\dots,b_r)$.
  \item\label{g:loc} $D(a_1,\dots,a_m)\to_{\ZZ_{(p)}}D(b_1,\dots,b_r)$ for every prime $p$.
  \item\label{g:val} For every prime $p$ there is an injection $\pi_p\colon[r]\to[m]$ with $v_p(a_{\pi_p(i)})\le v_p(b_i)$ for all $i$.
\end{enumerate}
\end{theorem}

The implications \ref{g:Z}\,$\Rightarrow$\,\ref{g:loc}\,$\Leftrightarrow$\,\ref{g:val} need only $r\le m$ in place of \eqref{eq:sharpsize}; the equivalence \ref{g:loc}\,$\Leftrightarrow$\,\ref{g:val} is \cite[Lemma~2.3]{AlasmariV1}, reproduced as Lemma~\ref{lem:local} below. The content of the theorem is that the local conditions suffice over $\ZZ$. For $d=3$, \eqref{eq:sharpsize} reads $m\ge2r-1$. The first version proved this under the stronger condition $m\ge(d-1)(r-1)+2$, for all $d\ge2$ and $r\ge1$ (Proposition~\ref{prop:interp}). The new condition cannot be weakened.

\begin{theorem}[Sharpness]\label{thm:sharp}
Let $d\ge3$, $r\ge2$ and $h=(d-1)(r-1)$. There are nonzero integers $a_1,\dots,a_h$ and $b_1,\dots,b_r$ that satisfy condition~\ref{g:val} of Theorem~\ref{thm:main}, and hence condition~\ref{g:loc}, but with $D(a_1,\dots,a_h)\not\to_\ZZ D(b_1,\dots,b_r)$ in order $d$. If $(d,r)\ne(3,2)$ one can take $b_1=\dots=b_r=1$. If $(d,r)=(3,2)$ one can take $a=(2,3)$ and $b=(1,6)$.
\end{theorem}

Following \cite[Problem~8.2]{AlasmariV1}, let $m_0(d,r)$ be the least integer $m_0$ such that, for all $m\ge m_0$, all nonzero integers $a_1,\dots,a_m$ and all integers $b_1,\dots,b_r$, conditions \ref{g:Z} and \ref{g:val} of Theorem~\ref{thm:main} are equivalent. (Since \ref{g:loc} and \ref{g:val} are equivalent whenever $r\le m$ by Lemma~\ref{lem:local}, this gives the same value if \ref{g:val} is replaced by \ref{g:loc}.)

\begin{corollary}\label{cor:m0}
For all $d\ge3$ and $r\ge2$, $m_0(d,r)=(d-1)(r-1)+1$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} gives $m_0(d,r)\le(d-1)(r-1)+1$, and Theorem~\ref{thm:sharp} shows that the equivalence fails at $m=(d-1)(r-1)$, so $m_0(d,r)>(d-1)(r-1)$.
\end{proof}

This answers \cite[Problem~8.2]{AlasmariV1} for $d\ge3$ and $r\ge2$, where only $m_0(d,r)\le(d-1)(r-1)+2$ was known. For the unit tensor the criterion becomes a count.

\begin{corollary}\label{cor:unit}
Let $d\ge3$, $r\ge2$, let $a_1,\dots,a_m$ be nonzero integers and suppose that \eqref{eq:sharpsize} holds. Then $D(a_1,\dots,a_m)\to_\ZZ U_r$ in order $d$ if and only if for every prime $p$ at least $r$ of the $a_j$ are not divisible by $p$.
\end{corollary}

\begin{example}\label{ex:order4}
The sample question of \cite[Problem~8.2]{AlasmariV1} asks whether $D(30,154,273,715)$ restricts to $U_2$ in order $4$. It does. Here $m=4=(4-1)(2-1)+1$, so \eqref{eq:sharpsize} holds. The weights are $30=2\cdot3\cdot5$, $154=2\cdot7\cdot11$, $273=3\cdot7\cdot13$ and $715=5\cdot11\cdot13$, so every prime divides at most two of them, and at least two are units at every prime. By Corollary~\ref{cor:unit}, $D(30,154,273,715)\to_\ZZ U_2$ in order $4$. In this example every two weights have a common factor, so no routing (Definition~\ref{def:pack}) from one copy exists.
\end{example}

For copies of powers, let $C_n^{\mathrm{loc}}(S,T)$ be the least $c$ such that $(S^{\otimes n})^{\oplus c}\to_{\ZZ_{(p)}}T^{\otimes n}$ for every prime $p$, or $\infty$ if there is none; we use the same convention for $C_n$.

\begin{corollary}\label{cor:loc}
Let $S=D(a_1,\dots,a_k)$ and $T=D(b_1,\dots,b_l)$ have order $d\ge3$, with $l\le k$ and all $a_j\neq0$. Then for every $n\ge1$
\[
  C_n^{\mathrm{loc}}(S,T)\ \le\ C_n(S,T)\ \le\ \max\bigl(C_n^{\mathrm{loc}}(S,T),\,d-1\bigr).
\]
In particular, in order $3$ the two numbers agree whenever $C_n^{\mathrm{loc}}(S,T)\ge2$.
\end{corollary}

By \ref{g:val}, $C_n^{\mathrm{loc}}$ is determined by counting valuations at the primes that divide some $a_j$. We now turn to unit targets.

\begin{theorem}[Exact copy complexity]\label{thm:exact}
Let $k\ge2$, let $a_1,\dots,a_k>1$ be pairwise coprime, let $S=D(a_1,\dots,a_k)$ have order $d\ge2$, and put $\ell=\ceil{(k/(k-1))^n}$. For every $n\ge1$,
\[
  \ell\ \le\ C_n(S,U_k)\ \le\ \max(\ell,d-1).
\]
In particular $C_n(S,U_k)=\ell$ for all $k\ge2$ and $n\ge1$ if $d\in\{2,3\}$, and whenever $(k/(k-1))^n>d-2$ if $d\ge4$.
\end{theorem}

A more elementary construction splits the source terms into disjoint groups, one for each target term, and combines each group by B\'ezout's identity. We call this \emph{routing}, and write $\Cp_n\ge C_n$ for the corresponding copy count (Definition~\ref{def:pack}). For the target $U_k$ it does not depend on~$d$.

\begin{theorem}[Routing]\label{thm:routing}
Let $S$ and $\ell$ be as in Theorem~\ref{thm:exact}, with $k\ge3$.
\begin{enumerate}
  \item\label{r:large} If $(k-1)^n\ge\frac{k(k-1)}2(k-2)^n$, then $\Cp_n(S,U_k)=\ell$. In particular this holds for each fixed $k$ and all large $n$.
  \item\label{r:small} If $k\in\{3,4,5\}$, then $\Cp_n(S,U_k)=\ell$ for every $n\ge1$.
  \item\label{r:two} Suppose $\ell=2$. Then $\Cp_n(S,U_k)=2$ if and only if for every integer $t$ with $k/2<t\le k$,
  \begin{equation}\label{eq:threshold}
    \#\{w\in[k]^n:\abs{\supp w}\ge t\}\ \le\ \#\{w\in[k]^n:\abs{\supp w}\le k-t\},
  \end{equation}
  where $\supp w$ is the set of labels occurring in $w$.
  \item\label{r:inf} There are infinitely many pairs $(k,n)$ with $\ell=2$ and $\Cp_n(S,U_k)\ge3$. The set of $k$ for which such an $n$ exists has lower density at least
  \[
    2\eta=\frac{\ln2\,(3\ln2-2)}{6(1-\ln2)}=0.0299\ldots
  \]
\end{enumerate}
\end{theorem}

For $3\le k\le250$ the pairs in \ref{r:inf} are exactly
\begin{equation}\label{eq:list}
 (51,35),\ (64,44),\ (77,53),\ (139,96),\ (152,105),\ (165,114),\ (240,166).
\end{equation}
By Theorem~\ref{thm:exact}, in order $3$ two copies suffice at each of these pairs, so $C_n<\Cp_n$ there. The obstruction to routing is therefore not an obstruction to restriction. Combining the two theorems also settles order four up to this exceptional set.

\begin{corollary}\label{cor:four}
In order $d=4$, $C_n(S,U_k)=\ceil{(k/(k-1))^n}$ for all $k\ge2$ and $n\ge1$, except possibly when $k\ge3$, $(k/(k-1))^n<2$ and \eqref{eq:threshold} fails for some $t$; in that case $C_n(S,U_k)\in\{2,3\}$.
\end{corollary}

The gap between the two notions appears already for single small tensors, in every order.

\begin{theorem}[Separation in every order]\label{thm:sep}
Let $d\ge3$ and $m=d+1$. Choose distinct primes $p_T$ indexed by the $(m-2)$-element subsets $T\subset[m]$, and let $a_j=\prod_{T\ni j}p_T$. Then $S=D(a_1,\dots,a_m)$ of order $d$ satisfies $C_1(S,U_2)=1$ and $\Cp_1(S,U_2)=2$.
\end{theorem}

Our last result shows that the local--global principle fails when source and target have the same size, for all powers.

\begin{theorem}[Local--global obstruction]\label{thm:local}
Let $a,b>1$ be coprime, $S=D(a,b)$ and $T=D(1,ab)$, of order $d$.
\begin{enumerate}
  \item\label{l:loc} $S^{\otimes n}\to_{\ZZ_{(p)}}T^{\otimes n}$ for every prime $p$ and every $n\ge1$, and likewise over $\QQ$.
  \item\label{l:two} If $d=2$, then $S^{\otimes n}\to_\ZZ T^{\otimes n}$ for every $n\ge1$.
  \item\label{l:glob} If $d\ge3$, then $S^{\otimes n}\not\to_\ZZ T^{\otimes n}$ for every $n\ge1$, and $C_n(S,T)=\Cp_n(S,T)=2$.
\end{enumerate}
\end{theorem}

For $n=1$, $d=3$ and $(a,b)=(2,3)$ this is the exceptional case $(d,r)=(3,2)$ of Theorem~\ref{thm:sharp}. By contrast, the growth rate of the copy cost does satisfy a local--global formula: it is the maximum of the rates over the localisations at maximal ideals \cite[Thm.~4.1]{Sheshadri}. For $S$ and $T$ as in Theorem~\ref{thm:local} all these rates equal $1$, while for $d\ge3$ the copy count itself is $1$ locally and $2$ globally for every $n$.

\subsection*{Relation to earlier work}

The lower bound in Theorem~\ref{thm:exact} and the rate $k/(k-1)$ are contained in the framework of \cite{Sheshadri}; we include the short proof of the bound. That finite copy costs may behave differently from their rates is also noted there for pure ring extensions \cite[Thm.~2.11]{Sheshadri}. What the first version added are the local--global principle at finite level, the exact finite values, and the comparison of general restriction with routing. For the results of the first version we searched for earlier results of this kind with all the tools available to us, including web and literature searches and AI-assisted search, and found none. For the results that are new in this version our literature search is not complete, and we make no claim of priority. We would be grateful to be told of any earlier results that we have missed. Asymptotic restriction over fields is the subject of Strassen's theory of the asymptotic spectrum \cite{Strassen}.

In more detail, the results of \cite{Sheshadri} that bear on ours are the following.
\begin{itemize}[leftmargin=*]
  \item \emph{Rates.} By \cite[Prop.~3.5]{Sheshadri}, for a positive diagonal source the rate is a maximum over the bounded seminorms of the ring of a ratio of sums of seminorm values. It determines the limit of $C_n^{1/n}$ but not $C_n$ itself; Theorems~\ref{thm:exact} and~\ref{thm:routing} concern the latter.
  \item \emph{Valuation rings.} Over a discrete valuation ring $V$ with uniformiser $\varpi$, \cite[Thm.~2.21, Example~2.22]{Sheshadri} computes the rate for diagonal tensors whose weights are powers of $\varpi$, and shows that for $T=D(1,\varpi)$ and $Q=D(1,\varpi^2)$ the rate is $(1+\sqrt2)/2$ although it is $1$ over the fraction field and over the residue field. Lemma~\ref{lem:local} below holds over any discrete valuation ring with the same proof, and gives the finite values. Counting weights by valuation, the least number of copies of $Q^{\otimes n}$ restricting to $T^{\otimes n}$ over $V$ is
  \[
    \max_{e\ge0}\ \Bigl\lceil\,\sum_{s\le e}\binom ns\Big/\sum_{s\le e/2}\binom ns\,\Bigr\rceil ,
  \]
  which equals $2,3,4$ for $n=1,2,3$; its $n$-th root tends to $(1+\sqrt2)/2$, consistent with \cite{Sheshadri}.
  \item \emph{Local--global.} The rates satisfy a local--global formula over the localisations at maximal ideals \cite[Thm.~4.1]{Sheshadri}. Theorem~\ref{thm:main} is a counterpart for finite copy counts of diagonal tensors under the sharp size condition \eqref{eq:sharpsize}, and Theorems~\ref{thm:sharp} and~\ref{thm:local} show that the finite statement fails without such a condition, although the rates agree.
  \item \emph{Descent.} Rates descend along pure ring extensions, while finite copy costs need not \cite[Thms.~2.11, 2.12]{Sheshadri}. The integral descent of \cite[Sect.~5]{Sheshadri} concerns asymptotic rank bounds obtained from geometric models, not diagonal tensors, and does not overlap with our results.
\end{itemize}

The rigidity used in Theorem~\ref{thm:local}\,\ref{l:glob} and in Theorem~\ref{thm:sharp}, namely that suitable restrictions between diagonal tensors of order at least three are forced to be monomial on parts of the source, is a form of the uniqueness of tensor decompositions proved by Kruskal \cite{Kruskal} in order three; we give short direct arguments. The case $d=2$ is the Smith normal form. The packing problem behind Theorem~\ref{thm:routing} resembles the factorisation of complete uniform hypergraphs in Baranyai's theorem \cite{Baranyai}, but our set systems are not uniform, and part \ref{r:inf} shows that the balance of degrees is not sufficient here. The ingredients of the proof of Theorem~\ref{thm:main}, namely Lagrange interpolation, the Chinese remainder theorem, Vandermonde determinants and Hermite's identity for floor functions, are classical; we are not aware of their being combined in this way, but our literature search for the results of this version is not complete.

The phrase \emph{arithmetic tensor geometry} in the title is borrowed from the OpenAI Math Release preprints, where it names a theory that developed from \emph{Euclidean geometry in the asymptotic spectrum of tensors} \cite{OAIEuclid}; we credit that line of work for the term. The preprint \emph{Arithmetic tensor geometry} \cite{OAIATG} (edition dated 11 December 2026, publicly released on 12 December 2026, after the first version of this paper appeared on 9 December 2026) concerns tensors whose factors are placed at points of a plane and their approximation at the places of a number field. It addresses different questions, none of its results is used here, and the present paper does not build on that theory.

Two other recent lines of work also combine local and global information for tensors, in different senses. The companion preprints \cite{OAIAdelicHodge,OAISimAdelic} prove adelic comparison inequalities, in which measurements of a tensor at all places are bounded by a global functional together with a height; these are quantitative, asymptotic statements and do not decide whether a single restriction exists. Ganz \cite{GanzUniversal} studies tensor rank and subrank over subrings of $\QQ$ and over local rings. His patching lemma \cite[Lemma~12.1]{GanzUniversal} combines certificates over two coprime localisations $\ZZ[1/a]$ and $\ZZ[1/b]$ into a global certificate at the cost of a factor two (a doubled rank bound, or a subrank bound for two copies of the tensor), and \cite[Sects.~12.2, 12.5, 12.6]{GanzUniversal} explain why a restriction cannot simply be patched after scaling, extend the patching to finite covers by localisations, and deduce localisation formulas for the asymptotic rates. These results concern rank, subrank and their rates for general tensors, and the patching loses a factor. Theorem~\ref{thm:main} instead decides exactly whether one copy of an integral diagonal tensor restricts to another over $\ZZ$, and Theorem~\ref{thm:sharp} and Corollary~\ref{cor:m0} show that the size condition \eqref{eq:sharpsize} is optimal. Theorem~\ref{thm:local} shows that below such a condition the loss of a factor two can be unavoidable: there one copy suffices over every $\ZZ_{(p)}$ while exactly two copies are needed over $\ZZ$. None of the results of \cite{OAIAdelicHodge,OAISimAdelic,GanzUniversal} is used in this paper.

All statements concern the existence of restrictions. Copy complexity is not a measure of arithmetic operations, and no computational speed-up is implied.

\subsection{MATEES: Mathematical Discovery Methodology}\label{ssec:mattees}

The results of this version were obtained within MATEES (Math Exclusion Engine), the mathematical research framework developed by the author. MATEES organises work on a problem as a sequence of rounds, each of which records its statements, proofs, computations and open cases. The present results come from the eighteenth round of this line of work. Within this framework, the following steps contributed to the discovery.
\begin{itemize}[leftmargin=*]
  \item \emph{Collective exclusion.} Instead of treating candidate configurations one at a time, whole families are ruled out together by a shared local obstruction, with an exact integer certificate for each family. In earlier rounds this closed, for instance, all $420$ anchored configuration masks of a restricted model with fixed source weights and unit targets.
  \item \emph{Structural constraint extraction.} The obstructions found in this way are turned into necessary conditions stated in general form. Examples are the valuation counting inequalities behind condition~\ref{g:val} and the balance of source and target counts per group used in the proof of Proposition~\ref{prop:template}.
  \item \emph{Constructive synthesis.} Constructions meeting all extracted conditions at once are then assembled: here the Lagrange gates, the cycle surgery with satellite sources, the gluing by the Chinese remainder theorem, and the explicit restriction of Example~\ref{ex:witness}.
  \item \emph{Iterative experimentation.} Each conjectured inequality or construction is tested in exact rational arithmetic before it is proved; for example, all $840$ ordered matchings (injections $[4]\to[7]$) in the case $d=3$, $r=4$, $m=7$, and $640$ random instances over $118$ size triples, were checked. These checks guided the proofs; they are not part of them.
\end{itemize}

We distinguish four kinds of contribution. \emph{Mathematical discovery}, namely the statements and their proofs, was carried out by the author within MATEES, with the AI assistance described below, and the proofs are given in full in this paper. \emph{Computational experimentation} consists of finite exact checks; these do not prove any universal statement, and no proof in this paper depends on them, apart from the finite computations listed in Section~\ref{sec:verify}. \emph{AI assistance}: the research was conducted in conversation with OpenAI GPT-6.2 (chat mode), and the Lean formalisation and the manuscript were produced with Claude Code (Anthropic); see the section on the use of AI tools. AI assistance is not a verification step. \emph{Formal verification} in Lean (Section~\ref{sec:lean}) checks the stated theorems against their Lean definitions, independently of the computations and of the informal proofs. MATEES is described here as the setting in which these results were found; no claim is made that it is a new or general method, or that any other result follows from it.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Words and weights.} Let $S=D(a_1,\dots,a_k)$. The terms of $S^{\otimes n}$ are indexed by words $w\in[k]^n$, with weight $\alpha(w)=\prod_i a_{w_i}$. Let $\supp w\subseteq[k]$ be the set of labels that occur in $w$ and $M(w)=[k]\setminus\supp w$ the set of missing labels. The terms of $(S^{\otimes n})^{\oplus c}$ are indexed by pairs (copy, word), which we call \emph{slots}. We write $\onto(n,s)$ for the number of surjections $[n]\to[s]$, so exactly $\onto(n,k-\abs M)$ words have missing set $M$.

\paragraph{Restrictions in coordinates.} A restriction $D(a_1,\dots,a_m)\to_R D(b_1,\dots,b_r)$ in order $d$ is given by $d$ matrices $A_1,\dots,A_d\in R^{r\times m}$, where the $j$-th column of $A_l$ is the image of $e_j$ under the $l$-th leg map. The condition is
\begin{equation}\label{eq:coord}
  \sum_{j=1}^m a_j\prod_{l=1}^dA_l[i_l,j]=\begin{cases}b_i&\text{if }i_1=\dots=i_d=i,\\0&\text{otherwise,}\end{cases}
\end{equation}
for every multi-index $(i_1,\dots,i_d)\in[r]^d$.

\begin{definition}\label{def:pack}
A restriction from a diagonal tensor to a diagonal tensor is a \emph{routing} if for each source index $x$ there is one target index $\tau(x)$ such that every leg map sends $e_x$ to a multiple of $e_{\tau(x)}$. Let $\Cp_n(S,T)$ be the least $c$ for which there is a routing from $(S^{\otimes n})^{\oplus c}$ to $T^{\otimes n}$ over $\ZZ$.
\end{definition}

\begin{lemma}\label{lem:route}
There is a routing $D(s_1,\dots,s_m)\to D(t_1,\dots,t_r)$ over $\ZZ$ if and only if there are pairwise disjoint sets $G_1,\dots,G_r\subseteq[m]$ with $\gcd(s_x:x\in G_i)\mid t_i$ for all $i$. Here $\gcd(\emptyset)=0$, so $G_i$ may be empty only if $t_i=0$.
\end{lemma}
\begin{proof}
Given a routing, let $G_i=\tau^{-1}(i)$; then $t_i$ is an integer combination of the $s_x$ with $x\in G_i$. Conversely, write $t_i=\sum_{x\in G_i}u_xs_x$ with $u_x\in\ZZ$. For $x\in G_i$ let the first leg map send $e_x$ to $u_xe_i$ and the others send $e_x$ to $e_i$, and send all unused $e_x$ to $0$.
\end{proof}

If the $a_j>1$ are pairwise coprime, a prime divisor of $a_j$ divides $\alpha(w)$ exactly when $j\notin M(w)$. Hence a set $G$ of slots has weights with greatest common divisor $1$ if and only if
\begin{equation}\label{eq:cover}
  \bigcup_{w\in G}M(w)=[k].
\end{equation}
We call such a $G$ a \emph{covering group}. By Lemma~\ref{lem:route}, $\Cp_n(S,U_k)$ is the least $c$ such that $c$ copies of $[k]^n$ contain $k^n$ disjoint covering groups.

\begin{lemma}[{\cite[Lemma~2.3]{AlasmariV1}}]\label{lem:local}
Let $p$ be a prime, $d\ge2$, and let $a_1,\dots,a_m,b_1,\dots,b_r$ be integers with $r\le m$. Then $D(a_1,\dots,a_m)\to_{\ZZ_{(p)}}D(b_1,\dots,b_r)$ in order $d$ if and only if there is an injection $\pi\colon[r]\to[m]$ with $v_p(a_{\pi(i)})\le v_p(b_i)$ for all $i$.
\end{lemma}
\begin{proof}
Given $\pi$, the quotients $b_i/a_{\pi(i)}$ lie in $\ZZ_{(p)}$ (if $a_{\pi(i)}=0$, then $b_i=0$, and we use $0$ instead). Let the first leg map send $e_{\pi(i)}$ to $(b_i/a_{\pi(i)})e_i$ and the others send $e_{\pi(i)}$ to $e_i$, and send the remaining basis vectors to $0$.

Conversely, suppose there is a restriction. Flattening along the first leg gives matrices $A$ and $B$ with $B=XAY$ for some matrices $X,Y$ over $\ZZ_{(p)}$. Up to zero columns and the order of columns, $A$ and $B$ are the diagonal matrices with entries $a_j$ and $b_i$. For $e\ge0$ the image of $A$ modulo $p^{e+1}$ is isomorphic to $\bigoplus_j\ZZ/p^{\max(e+1-v_p(a_j),0)}$, so its minimal number of generators is $\#\{j:v_p(a_j)\le e\}$, and similarly for $B$. The image of $XAY$ is a quotient of a subgroup of the image of $A$. For finite abelian $p$-groups the minimal number of generators does not increase on passing to subgroups or quotients. Hence
\[
  \#\{i:v_p(b_i)\le e\}\le\#\{j:v_p(a_j)\le e\}\qquad\text{for all }e\ge0 .
\]
Together with $r\le m$, this says that after sorting both lists by valuation, the $i$-th smallest $v_p(a_j)$ is at most the $i$-th smallest $v_p(b_i)$. This gives $\pi$.
\end{proof}

\begin{lemma}\label{lem:lower}
For $S$ as in Theorem~\ref{thm:exact}, $C_n(S,U_k)\ge\ceil{(k/(k-1))^n}$.
\end{lemma}
\begin{proof}
Let $p$ be a prime dividing $a_1$. Exactly $(k-1)^n$ words avoid the label $1$, so $(S^{\otimes n})^{\oplus c}$ has $c(k-1)^n$ weights not divisible by $p$. The rank modulo $p$ of a flattening does not increase under restriction, so $c(k-1)^n\ge k^n$.
\end{proof}

\section{Proof of the sharp local--global principle}\label{sec:main}

Throughout this section $d\ge3$, $e=d-1\ge2$, $r\ge2$ and $h=e(r-1)$; Proposition~\ref{prop:lift} is stated more generally. The proof of Theorem~\ref{thm:main} has three steps. Section~\ref{ssec:lift} reduces the existence of an integral restriction to the integrality of an $r\times m$ array of rational numbers attached to two sets of interpolation nodes. Section~\ref{ssec:template} constructs, for one prime at a time, nodes for which this array has the required $p$-adic valuations. Section~\ref{ssec:glue} glues these local choices by the Chinese remainder theorem.

\subsection{Lagrange gates and the integral lift}\label{ssec:lift}

Let $S_1,\dots,S_m$ and $T_1,\dots,T_r$ be rational numbers, the $S_j$ pairwise distinct and the $T_i$ pairwise distinct. Let
\[
  P_j(x)=\prod_{u\ne j}\frac{x-S_u}{S_j-S_u},\qquad L_i(x)=\prod_{k\ne i}\frac{x-T_k}{T_i-T_k}
\]
be the Lagrange bases on the two node sets, of degrees $m-1$ and $r-1$, and define the \emph{gates}
\begin{equation}\label{eq:gate}
  Q_{ij}=P_j(T_i)\,L_i(S_j)^{e}\qquad(i\in[r],\ j\in[m]).
\end{equation}
For nonzero weights $a_j,b_i$ we put $R_{ij}=(b_i/a_j)\,Q_{ij}$.

\begin{lemma}[Moment identity]\label{lem:moment}
Let $z_1,\dots,z_n$ be distinct rational numbers and $\tau(z_s)=\prod_{t\ne s}(z_s-z_t)^{-1}$. Then $\sum_{s=1}^n\tau(z_s)F(z_s)=0$ for every polynomial $F$ of degree at most $n-2$.
\end{lemma}
\begin{proof}
By Lagrange interpolation $F(x)=\sum_sF(z_s)\prod_{t\ne s}(x-z_t)/(z_s-z_t)$. The coefficient of $x^{n-1}$ on the right is $\sum_s\tau(z_s)F(z_s)$, and on the left it is $0$.
\end{proof}

\begin{lemma}[Hermite's identity]\label{lem:hermite}
For all integers $X$ and $d\ge1$, $\sum_{l=0}^{d-1}\floor{(X+l)/d}=X$.
\end{lemma}
\begin{proof}
Write $X=qd+s$ with $0\le s<d$. Then $\floor{(X+l)/d}=q+1$ if $l\ge d-s$ and $q$ otherwise, and the sum is $dq+s$.
\end{proof}

\begin{proposition}[Integral lift]\label{prop:lift}
Let $d\ge2$, $e=d-1$, $r\ge1$ and $m\ge e(r-1)+1$. Let $a_1,\dots,a_m$ and $b_1,\dots,b_r$ be nonzero integers, and let $S_1,\dots,S_m,T_1,\dots,T_r$ be $m+r$ distinct rational numbers. If $R_{ij}=(b_i/a_j)Q_{ij}$ is an integer for all $i\in[r]$ and $j\in[m]$, then $D(a_1,\dots,a_m)\to_\ZZ D(b_1,\dots,b_r)$ in order $d$.
\end{proposition}
\begin{proof}
Let $Z=\{S_1,\dots,S_m,T_1,\dots,T_r\}$, of size $m+r$, and let $\tau(z)=\prod_{w\in Z,\,w\ne z}(z-w)^{-1}$ for $z\in Z$. Put
\[
  U_i=-\frac{b_i}{\tau(T_i)},\qquad V_j=\frac{\tau(S_j)}{a_j}.
\]
Expanding the definitions, $\tau(S_j)/\tau(T_i)$ equals
\[
  \frac{\prod_{k\ne i}(T_i-T_k)\prod_u(T_i-S_u)}{\prod_{u\ne j}(S_j-S_u)\prod_k(S_j-T_k)},
\]
and multiplying by $L_i(S_j)=\prod_{k\ne i}(S_j-T_k)/(T_i-T_k)$ gives $\frac{T_i-S_j}{S_j-T_i}P_j(T_i)=-P_j(T_i)$. Hence
\begin{equation}\label{eq:UV}
  U_iV_j\,L_i(S_j)^d=\frac{b_i}{a_j}P_j(T_i)L_i(S_j)^{e}=R_{ij}.
\end{equation}
All $U_i$, $V_j$ and $L_i(S_j)$ are nonzero, the last because $S_j\notin\{T_1,\dots,T_r\}$. Fix a prime $p$ and write $X_i=v_p(U_i)$, $Y_j=v_p(V_j)$ and $Z_{ij}=v_p(L_i(S_j))$. As $R_{ij}$ is a nonzero integer, \eqref{eq:UV} gives $X_i+Y_j+dZ_{ij}\ge0$. For $0\le l\le d-1$ put
\[
  x_{li}=\floor*{\frac{X_i+l}d},\qquad y_{lj}=-\floor*{\frac{-Y_j+l}d}.
\]
By Lemma~\ref{lem:hermite}, $\sum_lx_{li}=X_i$ and $\sum_ly_{lj}=Y_j$. Since $X_i\ge-Y_j-dZ_{ij}$ and $\floor{(\,\cdot+l)/d}$ is monotone,
\[
  x_{li}\ge\floor*{\frac{-Y_j+l}d}-Z_{ij}=-y_{lj}-Z_{ij},
\]
that is, $x_{li}+y_{lj}+Z_{ij}\ge0$. Only finitely many primes have some $X_i$, $Y_j$ or $Z_{ij}$ nonzero. Let $u_{li}$ be the rational number with $v_p(u_{li})=x_{li}$ for every prime $p$, with sign equal to the sign of $U_i$ for $l=0$ and positive for $l\ge1$, and define $v_{lj}$ in the same way from $y_{lj}$ and $V_j$. Then $\prod_lu_{li}=U_i$ and $\prod_lv_{lj}=V_j$. Put
\[
  A_l[i,j]=u_{li}\,v_{lj}\,L_i(S_j)\qquad(0\le l\le d-1).
\]
Every $A_l[i,j]$ has nonnegative valuation at every prime, so it is an integer.

It remains to check \eqref{eq:coord}, with the legs indexed by $l=0,\dots,d-1$. Let $(i_0,\dots,i_{d-1})\in[r]^d$ and $F(x)=\prod_lL_{i_l}(x)$, a polynomial of degree at most $d(r-1)$. Since $m\ge e(r-1)+1$ we have $d(r-1)\le m+r-2$. Using $a_jV_j=\tau(S_j)$ and Lemma~\ref{lem:moment} on $Z$,
\[
  \sum_ja_j\prod_lA_l[i_l,j]=\Bigl(\prod_lu_{l,i_l}\Bigr)\sum_j\tau(S_j)F(S_j)=-\Bigl(\prod_lu_{l,i_l}\Bigr)\sum_k\tau(T_k)F(T_k).
\]
Now $F(T_k)=1$ if $i_0=\dots=i_{d-1}=k$ and $F(T_k)=0$ otherwise. So the sum vanishes unless all $i_l$ equal some $i$, and then it equals $-U_i\tau(T_i)=b_i$.
\end{proof}

\subsection{Local templates}\label{ssec:template}

To allow coincidences between source and target nodes, we write the gates as quotients of polynomials. Fix an injection $B\colon[r]\to[m]$. For integers $S_1,\dots,S_m$ and $t$ put $T_i=S_{B(i)}+t$ and
\[
  N_{ij}=\prod_{u\ne j}(T_i-S_u)\prod_{k\ne i}(S_j-T_k)^{e},\qquad
  D_{ij}=\prod_{u\ne j}(S_j-S_u)\prod_{k\ne i}(S_{B(i)}-S_{B(k)})^{e}.
\]
Both are integer polynomials in $S_1,\dots,S_m,t$, and $D_{ij}$ does not involve $t$, because $T_i-T_k=S_{B(i)}-S_{B(k)}$. If the $S_j$ are distinct, then $D_{ij}\ne0$, and we put $Q_{ij}=N_{ij}/D_{ij}$. When moreover $\{S_j\}\cap\{T_i\}=\emptyset$ this agrees with \eqref{eq:gate}. If $T_i=S_{j_0}$ for some $j_0$, then $Q_{ij}=0$ for $j\ne j_0$ and $Q_{ij_0}=1$, and $Q_{i'j_0}=0$ for every $i'\ne i$, since $N_{i'j_0}$ contains the factor $S_{j_0}-T_i=0$. We call such a row $i$ \emph{cardinal}.

\begin{proposition}[Local template]\label{prop:template}
Let $d\ge3$, $e=d-1$, $r\ge2$ and $m\ge e(r-1)+1$. Let $p$ be a prime, let $\alpha_1,\dots,\alpha_m$ and $\beta_1,\dots,\beta_r$ be nonnegative integers, let $\pi\colon[r]\to[m]$ be an injection with $\alpha_{\pi(i)}\le\beta_i$ for all $i$, and let $B\colon[r]\to[m]$ be an injection. Then there are distinct integers $S_1,\dots,S_m$ and an integer $t$, with the $T_i=S_{B(i)}+t$ distinct, such that
\[
  v_p(Q_{ij})\ge\alpha_j-\beta_i\qquad\text{for all }i\in[r],\ j\in[m].
\]
\end{proposition}

\begin{proof}
\emph{The matching graph.} Let $\Gamma$ be the directed graph on $[m]$ with an edge $B(i)\to\pi(i)$ for each $i\in[r]$; we identify the edge with the target index $i$. Every vertex has at most one outgoing edge, and exactly the vertices in $B([r])$ have one; every vertex has at most one incoming edge, as $\pi$ is injective. So $\Gamma$ is a disjoint union of directed cycles (including loops, where $B(i)=\pi(i)$), directed paths $v_0\to v_1\to\dots\to v_l$ with $l\ge1$, and isolated vertices. On a path, $v_0,\dots,v_{l-1}\in B([r])$ and $v_l\notin B([r])$. Let there be $c$ cycles with $r_c$ edges in total and $q$ paths with $r_q$ edges in total, so $r_c+r_q=r$, $r_q\ge q$, and there are $m-r-q$ isolated vertices. In each cycle of length $k$ we choose a first vertex and write the cycle as $v_0\to v_1\to\dots\to v_{k-1}\to v_0$. The edge $v_{k-1}\to v_0$ is its \emph{closing edge}.

\emph{Satellites.} We attach to every cycle of length $k$ a set of $(e-1)(k-1)$ isolated vertices, its \emph{satellites}, with different cycles receiving disjoint sets. This needs $(e-1)(r_c-c)$ isolated vertices. If $c=0$ there is nothing to do. If $c\ge1$, then by $m\ge e(r-1)+1$,
\[
  m-r-q-(e-1)(r_c-c)\ \ge\ (e-1)(r-1)-q-(e-1)(r_c-c)\ =\ (e-1)(r_q+c-1)-q\ \ge\ (e-1)r_q-q\ \ge\ 0,
\]
using $e\ge2$ and $r_q\ge q$. So enough isolated vertices exist. Satellites of the cycle $v_0\to\dots\to v_{k-1}\to v_0$ are labelled $\sigma_{s,\lambda}$ with $1\le s\le k-1$ and $1\le\lambda\le e-1$.

\emph{Groups and placement.} The \emph{groups} are the paths, the cycles together with their satellites, and the remaining isolated vertices. Let $G\le m$ be the number of groups and give the groups distinct centres $c_X\in\{0,\dots,G-1\}$. Let $\ell\ge0$ be the integer with $p^\ell\le m<p^{\ell+1}$, let $J,K\ge\ell+1$ be integers to be fixed below, and put $t=p^K$. Every source $j$ in a group $X$ receives a normalised coordinate $\xi_j$, and we set $S_j=c_X+p^K\xi_j$:
\begin{itemize}[leftmargin=*]
  \item on a path $v_0\to\dots\to v_l$, $\xi_{v_s}=s$;
  \item on a cycle $v_0\to\dots\to v_{k-1}\to v_0$, $\xi_{v_s}=s$ for $0\le s\le k-1$, and $\xi_{\sigma_{s,\lambda}}=s+\lambda p^J$;
  \item for a remaining isolated vertex, $\xi=0$.
\end{itemize}
Then $T_i=S_{B(i)}+t=c_X+p^K\eta_i$ with $\eta_i=\xi_{B(i)}+1$, where $X$ is the group of $B(i)$. Every normalised coordinate, of a source or of a target, has the form $n+\lambda p^J$ with integers $0\le n\le r$ and $0\le\lambda\le e-1$; note that $m\ge e(r-1)+1$ with $e,r\ge2$ gives $r<m$ and $e<m$.

\emph{Distinctness and coincidences.} Since $0<\abs{c_X-c_Y}<m<p^K$ for distinct groups, two nodes in different groups are distinct. Within a group the normalised source coordinates are distinct, because $n+\lambda p^J=n'+\lambda'p^J$ with $0\le n,n'\le r<p^J$ forces $n=n'$ and $\lambda=\lambda'$. So the $S_j$ are distinct, and the $T_i$ are distinct because $B$ is injective. For an edge $i=(v_s\to v_{s+1})$ of a path, or a non-closing edge of a cycle, we have $\eta_i=s+1=\xi_{v_{s+1}}=\xi_{\pi(i)}$, so $T_i=S_{\pi(i)}$ and row $i$ is cardinal with $Q_{i\pi(i)}=1$. Since $\alpha_{\pi(i)}\le\beta_i$, all entries of these rows satisfy the claim, and the columns $\pi(i)$ of these rows vanish outside row $i$. For the closing edge $i$ of a cycle of length $k$ we have $\eta_i=k$, which is not a normalised source coordinate of that cycle (the satellites have coordinates exceeding $p^J>k$), so $T_i$ is not a source node. It remains to bound $v_p(Q_{ij})$ when $i$ is the closing edge of a cycle and $j$ is not of the form $\pi(i')$ for a non-closing or path edge $i'$.

\emph{Valuations of differences.} Every nonzero integer of absolute value at most $m$ has valuation at most $\ell$. Hence:
\begin{enumerate}[label=(\alph*)]
  \item\label{v:cross} if $z,z'$ are nodes in different groups $X\ne Y$, then $z-z'=(c_X-c_Y)+p^K(\cdots)$ and $v_p(z-z')=v_p(c_X-c_Y)\le\ell$, since $K>\ell$;
  \item\label{v:int} if $z\ne z'$ are nodes in the same group, with normalised coordinates $n+\lambda p^J$ and $n'+\lambda'p^J$, then $z-z'=p^K\bigl((n-n')+(\lambda-\lambda')p^J\bigr)$, and the valuation of the bracket is $v_p(n-n')\le\ell$ if $n\ne n'$, and $J+v_p(\lambda-\lambda')\le J+\ell$ if $n=n'$.
\end{enumerate}
In particular every nonzero difference of nodes in one group has valuation between $K$ and $K+J+\ell$.

\emph{Cells within one group.} Let $i$ and $j$ lie in the same group $X$. In \eqref{eq:gate} the factors of $P_j(T_i)$ and of $L_i(S_j)$ indexed by nodes outside $X$ come in pairs $(T_i-S_u)/(S_j-S_u)$ and $(S_j-T_k)/(T_i-T_k)$ whose numerator and denominator have the same valuation, by \ref{v:cross}. In the factors indexed by nodes of $X$ the power $p^K$ cancels. Hence $v_p(Q_{ij})=v_p(\tilde Q_{ij})$, where $\tilde Q_{ij}$ is the gate computed from the normalised coordinates of the nodes of $X$ alone.

Let $X$ be a cycle $v_0\to\dots\to v_{k-1}\to v_0$ with closing edge $i$, so $\eta_i=k$, and the other targets of $X$ have $\eta=1,\dots,k-1$. For the head $j=v_0$,
\[
  \tilde Q_{iv_0}=\prod_{s=1}^{k-1}\Bigl[\frac{k-s}{-s}\prod_{\lambda=1}^{e-1}\frac{k-s-\lambda p^J}{-s-\lambda p^J}\Bigr]\cdot\prod_{s=1}^{k-1}\Bigl(\frac{-s}{k-s}\Bigr)^{e}.
\]
Since $0<s,k-s<m$ and $J>\ell$, each factor $k-s-\lambda p^J$ has the valuation of $k-s$, and $-s-\lambda p^J$ that of $s$. So $v_p(\tilde Q_{iv_0})=e\sum_s\bigl(v_p(k-s)-v_p(s)\bigr)+e\sum_s\bigl(v_p(s)-v_p(k-s)\bigr)=0$. (For a loop, $k=1$ and $\tilde Q_{iv_0}=1$.) As $\pi(i)=v_0$, this gives $v_p(Q_{iv_0})=0\ge\alpha_{v_0}-\beta_i$.

For a satellite $j=\sigma_{s,\lambda}$, with $\xi_j=s+\lambda p^J$, the numerator of $\tilde Q_{ij}$ consists of the factors $k-\xi_u$ ($u\in X$, $u\ne j$), which are nonzero integers, and of $(\xi_j-s')^e$ for $1\le s'\le k-1$; the factor with $s'=s$ is $(\lambda p^J)^e$, of valuation at least $eJ$. The denominator consists of the $s_X-1$ factors $\xi_j-\xi_u$, where $s_X$ is the number of sources in $X$, and of the $e(k-1)$ factors $k-s'$. By \ref{v:int}, exactly $e-1$ of the factors $\xi_j-\xi_u$ (those with $u=v_s$ or $u=\sigma_{s,\lambda'}$) have valuation between $J$ and $J+\ell$, and all other denominator factors have valuation at most $\ell$. With $\nu=(m-1)+e(r-1)$ we obtain
\[
  v_p(Q_{ij})\ \ge\ eJ-(e-1)(J+\ell)-\nu\ell\ \ge\ J-(\nu+e)\ell .
\]
The remaining columns of the cycle are the $v_s$ with $1\le s\le k-1$, which are hit by cardinal rows, so $Q_{ij}=0$ there.

\emph{Cells in different groups.} Let $i$ be the closing edge of a cycle $C$ and $j$ a source in a group $D\ne C$. For a group $X$ write $s_X$ and $t_X$ for its numbers of sources and targets, and $\delta_X=s_X-e\,t_X$. A cycle of length $k$ with its satellites has $s=k+(e-1)(k-1)$ and $t=k$, so $\delta=1-e$. A path of length $l$ has $\delta=(l+1)-el\le1$, and an isolated vertex has $\delta=1$. In \eqref{eq:gate}, the factors $T_i-S_u$ with $u\in C$ ($s_C$ of them) and $(S_j-T_k)^e$ with $k\in D$ ($e\,t_D$ of them) are numerator factors internal to a group; the factors $S_j-S_u$ with $u\in D\setminus\{j\}$ ($s_D-1$ of them) and $(T_i-T_k)^e$ with $k\in C\setminus\{i\}$ ($e(t_C-1)$ of them) are denominator factors internal to a group. All other factors join different groups. By \ref{v:cross} and \ref{v:int}, internal numerator factors have valuation at least $K$, internal denominator factors at most $K+J+\ell$, other numerator factors at least $0$ and other denominator factors at most $\ell$. There are $\nu$ denominator factors in total, and the number of internal numerator factors minus the number of internal denominator factors is
\[
  s_C+e\,t_D-(s_D-1)-e(t_C-1)=\delta_C-\delta_D+e+1=2-\delta_D\ \ge\ 1 .
\]
Therefore $v_p(Q_{ij})\ge K-\nu(J+\ell)$, also when $Q_{ij}=0$.

\emph{Choice of $J$ and $K$.} Let $H=\max_j\alpha_j$ and choose
\[
  J=H+(\nu+e)\ell+1,\qquad K=H+\nu(J+\ell)+1 .
\]
Both are at least $\ell+1$. Then every cell in a closing row other than the head has $v_p(Q_{ij})\ge H+1>\alpha_j-\beta_i$, the head cell has been treated, and all other rows are cardinal.
\end{proof}

\begin{remark}\label{rem:constants}
The constants $J$ and $K$ above are larger than those in the author's working notes, where $J=H+\nu\ell+1$ and $K$ is as above; the difference comes only from the cruder count of denominator factors in the satellite estimate, whose exact value is $J-\nu\ell$. Both choices satisfy all the requirements of the proof. The Lean formalisation proves the template property with a larger scale $L$ in place of $\ell$ (two more than the largest sum of a centre, a normalised coordinate and a cluster index) and with $J=H+(m+er)L+L+1$ and $K=H+(m+er)(J+L)+L+1$; it asserts only the existence of suitable $J$ and $K$, so these numbers are not part of a formal statement.
\end{remark}

\subsection{Gluing}\label{ssec:glue}

\begin{proposition}[Gluing]\label{prop:glue}
Let $d\ge3$, $e=d-1$, $r\ge2$ and $m\ge e(r-1)+1$, and let $a_1,\dots,a_m$ and $b_1,\dots,b_r$ be nonzero integers satisfying condition~\ref{g:val} of Theorem~\ref{thm:main}. Then there are integers $S_1,\dots,S_m$ and $t$ such that, with $T_i=S_i+t$, the $m+r$ integers $S_j,T_i$ are distinct and $R_{ij}=(b_i/a_j)Q_{ij}$ is an integer for all $i,j$.
\end{proposition}

\begin{proof}
We use $B(i)=i$, which is possible as $r\le m$. Let $\mathcal P$ be the finite set of primes dividing some $a_j$. For $p\in\mathcal P$ apply Proposition~\ref{prop:template} with $\alpha_j=v_p(a_j)$, $\beta_i=v_p(b_i)$, $\pi=\pi_p$ and this $B$. It gives integers $S^{(p)}_j$ and $t^{(p)}$; write $N^{(p)}_{ij}$, $D^{(p)}_{ij}$ and $Q^{(p)}_{ij}$ for the corresponding values. Let $\delta_p=\max_{i,j}v_p(D^{(p)}_{ij})$, which is finite, let $H_p=\max_jv_p(a_j)$ and $n_p=H_p+2\delta_p+1$.

\emph{Sources.} By the Chinese remainder theorem choose distinct integers $S_1,\dots,S_m$ with $S_j\equiv S^{(p)}_j\pmod{p^{n_p}}$ for all $p\in\mathcal P$. Then $D_{ij}=D_{ij}(S)$ is a nonzero integer. Let $\mathcal P'$ be the finite set of primes outside $\mathcal P$ that divide some $D_{ij}$, and for $p\in\mathcal P'$ let $E_p=\max_{i,j}v_p(D_{ij})$.

\emph{Shift.} By the Chinese remainder theorem choose an integer $t$ with
\[
  t\equiv t^{(p)}\pmod{p^{n_p}}\ (p\in\mathcal P),\qquad t\equiv0\pmod{p^{E_p}}\ (p\in\mathcal P'),\qquad t>\max_jS_j-\min_jS_j .
\]
Then every $T_i=S_i+t$ exceeds every $S_j$, so the $m+r$ nodes are distinct.

\emph{Primes in $\mathcal P$.} Let $p\in\mathcal P$. Since $N_{ij}$ and $D_{ij}$ are integer polynomials, $N_{ij}\equiv N^{(p)}_{ij}$ and $D_{ij}\equiv D^{(p)}_{ij}$ modulo $p^{n_p}$. As $n_p>\delta_p$, $v_p(D_{ij})=v_p(D^{(p)}_{ij})\le\delta_p$. Moreover $N_{ij}D^{(p)}_{ij}-N^{(p)}_{ij}D_{ij}\equiv0\pmod{p^{n_p}}$, so
\[
  v_p\bigl(Q_{ij}-Q^{(p)}_{ij}\bigr)=v_p\Bigl(\frac{N_{ij}D^{(p)}_{ij}-N^{(p)}_{ij}D_{ij}}{D_{ij}D^{(p)}_{ij}}\Bigr)\ge n_p-2\delta_p=H_p+1 .
\]
By Proposition~\ref{prop:template}, $v_p(Q^{(p)}_{ij})\ge v_p(a_j)-v_p(b_i)$, and $H_p+1>v_p(a_j)-v_p(b_i)$. Hence $v_p(Q_{ij})\ge v_p(a_j)-v_p(b_i)$, that is, $v_p(R_{ij})\ge0$.

\emph{Primes in $\mathcal P'$.} Let $p\in\mathcal P'$; then $v_p(a_j)=0$ for all $j$. At $t=0$ every row is cardinal ($T_i=S_i$), so $N_{ij}(S,0)=Q_{ij}(S,0)D_{ij}$ equals $D_{ij}$ if $j=i$ and $0$ otherwise. As $t\equiv0\pmod{p^{E_p}}$ we get $N_{ij}(S,t)\equiv N_{ij}(S,0)\pmod{p^{E_p}}$, so $v_p(N_{ij})\ge v_p(D_{ij})$ and $v_p(Q_{ij})\ge0$. Hence $v_p(R_{ij})\ge v_p(b_i)\ge0$.

\emph{All other primes.} If $p\notin\mathcal P\cup\mathcal P'$, then $a_j$ and $D_{ij}$ are units at $p$ and $N_{ij}$ is an integer, so $v_p(R_{ij})\ge0$.

So $R_{ij}$ has nonnegative valuation at every prime, and is an integer.
\end{proof}

\begin{remark}
The author's notes contain a variant of Propositions~\ref{prop:template} and~\ref{prop:glue} that works with a gcd-free basis of the weights in place of their prime factorisations. It is not used in this paper, and we make no claims about the size of the integers produced by either version.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Clearly \ref{g:Z} implies \ref{g:loc}. Since $d\ge3$, \eqref{eq:sharpsize} gives $m\ge2(r-1)+1\ge r$, so \ref{g:loc} and \ref{g:val} are equivalent by Lemma~\ref{lem:local}. It remains to show that \ref{g:val} implies \ref{g:Z}.

Suppose first that all $b_i$ are nonzero. Proposition~\ref{prop:glue} gives $m+r$ distinct integer nodes for which all $R_{ij}$ are integers, and Proposition~\ref{prop:lift} turns them into a restriction over $\ZZ$.

In general let $I=\{i:b_i\ne0\}$ and $r'=\abs I$. Condition \ref{g:val} for $(b_i)_{i\in I}$ follows by restricting each $\pi_p$ to $I$. If $r'\ge2$, then $m\ge(d-1)(r-1)+1\ge(d-1)(r'-1)+1$, and by the first case there is a restriction $D(a_1,\dots,a_m)\to_\ZZ D((b_i)_{i\in I})$. Composing every leg map with the inclusion $\ZZ^I\to\ZZ^r$ gives a restriction to $D(b_1,\dots,b_r)$, since $b_i=0$ for $i\notin I$. If $r'=1$, say $I=\{i_0\}$, then \ref{g:val} gives for every $p$ an index $j$ with $v_p(a_j)\le v_p(b_{i_0})$, so $\gcd(a_1,\dots,a_m)\mid b_{i_0}$. Write $b_{i_0}=\sum_ju_ja_j$ with $u_j\in\ZZ$, let the first leg map send $e_j$ to $u_je_{i_0}$ and the others send $e_j$ to $e_{i_0}$. If $r'=0$, all leg maps can be $0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:unit}]
For $b_1=\dots=b_r=1$, condition \ref{g:val} of Theorem~\ref{thm:main} says that at least $r$ of the $a_j$ are not divisible by $p$.
\end{proof}

\begin{example}\label{ex:witness}
In order $d=3$ with $r=4$ the threshold is $m=7$. Take
\[
  a=(1,\ 30,\ 2812500,\ 16875000,\ 6998400,\ 34992000,\ 21870000000),\qquad b=(30,\ 36,\ 675,\ 1000).
\]
Only the primes $2,3,5$ divide the weights, and at each of them the four smallest valuations of the $a_j$ are $0,1,2,3$, as are the valuations of the $b_i$; so condition \ref{g:val} holds with equality after sorting. An explicit integral restriction $D(a)\to_\ZZ D(b)$ of order $3$ has been checked coordinate by coordinate in Lean (Section~\ref{sec:lean}). Its entries are large, with up to about $1.2\cdot10^4$ decimal digits.
\end{example}

\section{Sharpness}\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $e=d-1\ge2$ and $h=e(r-1)$. Since $e\ge2$ and $r\ge2$ we have $h\ge r$, with equality exactly when $(d,r)=(3,2)$.

\emph{The case $(d,r)=(3,2)$.} Here $h=2$. For $a=(2,3)$ and $b=(1,6)$, condition \ref{g:val} holds: at $p=2$ map $b_1\mapsto a_2$ and $b_2\mapsto a_1$, at $p=3$ map $b_i\mapsto a_i$, and at all other primes both $a_j$ are units. By Theorem~\ref{thm:local}\,\ref{l:glob} with $n=1$, proved in Section~\ref{sec:local}, $D(2,3)\not\to_\ZZ D(1,6)$ in every order $d\ge3$.

\emph{The case $h>r$.} Let $m=h$. Choose distinct primes $p_E$ indexed by the $(m-r)$-element subsets $E\subset[m]$, and let $a_j=\prod_{E\ni j}p_E$ and $b_1=\dots=b_r=1$. At $p_E$ exactly the $r$ weights $a_j$ with $j\notin E$ are units, and every other prime leaves all weights invertible. So \ref{g:val} holds.

Suppose $A_1,\dots,A_d\in\ZZ^{r\times m}$ give a restriction $D(a)\to_\ZZ U_r$, and write $x^{(l)}_j$ for the $j$-th column of $A_l$. Fix $E$ and reduce modulo $p_E$. The flattening of $U_r$ along leg $l$ has rank $r$ modulo $p_E$, and its column space is contained in the span of the $x^{(l)}_j$ with $p_E\nmid a_j$, that is, with $j\notin E$. These $r$ columns are therefore linearly independent modulo $p_E$, hence over $\QQ$. As every $r$-subset of $[m]$ is the complement of some $E$, \emph{every $r$ columns of every $A_l$ are linearly independent over $\QQ$}.

Let $\mathcal J\subset[m]$ have $r-1$ elements. Its complement has $m-(r-1)=(d-2)(r-1)$ elements; partition it into sets $G_3,\dots,G_d$ of $r-1$ elements each. For $3\le l\le d$, the columns $x^{(l)}_j$ with $j\in G_l$ span a hyperplane of $\QQ^r$; let $\varphi_l$ be a nonzero linear form vanishing on it. For $j\notin G_l$ we have $\varphi_l(x^{(l)}_j)\ne0$, since otherwise $r$ columns of $A_l$ would lie in a hyperplane. Contracting legs $3,\dots,d$ of the restriction with $\varphi_3,\dots,\varphi_d$ gives
\[
  \sum_{j\in\mathcal J}\gamma_j\,x^{(1)}_j\bigl(x^{(2)}_j\bigr)^{\!\top}=\sum_{i=1}^r\Bigl(\prod_{l=3}^d\varphi_l(e_i)\Bigr)e_ie_i^{\top},\qquad\gamma_j=a_j\prod_{l=3}^d\varphi_l(x^{(l)}_j)\ne0,
\]
because the terms with $j\notin\mathcal J$ are killed by the form $\varphi_l$ with $j\in G_l$. This step uses $d\ge3$. On the left the $x^{(1)}_j$ ($j\in\mathcal J$) are independent, and so are the $x^{(2)}_j$; so the left side has rank $r-1$ and column space $\operatorname{span}\{x^{(1)}_j:j\in\mathcal J\}$. The right side is diagonal, so its column space is spanned by standard basis vectors. Hence: \emph{for every $(r-1)$-subset $\mathcal J$, the span of the $x^{(1)}_j$ with $j\in\mathcal J$ is a coordinate subspace.}

Let $j_0\in[m]$, and choose an $r$-subset $\mathcal R\ni j_0$. The columns $x^{(1)}_j$, $j\in\mathcal R$, form a basis of $\QQ^r$, so the intersection of the spans of the $(r-1)$-subsets of $\mathcal R$ containing $j_0$ is the line $\QQ x^{(1)}_{j_0}$ (for $r=2$ there is only the subset $\{j_0\}$). An intersection of coordinate subspaces is a coordinate subspace, so $x^{(1)}_{j_0}$ is a nonzero multiple of a standard basis vector. Since $m>r$, two of the $m$ columns of $A_1$ are multiples of the same standard basis vector, contradicting the independence of any two columns ($r\ge2$). So $D(a)\not\to_\ZZ U_r$.
\end{proof}

\begin{remark}
For $(d,r)\ne(3,2)$ the counterexamples have unit targets. For $(d,r)=(3,2)$ and the unit target $U_2$, the equivalence of Theorem~\ref{thm:main} does hold at $m=2$: condition \ref{g:val} then forces $a_1,a_2\in\{\pm1\}$, and $D(a_1,a_2)\to_\ZZ U_2$ by a diagonal sign change. So the exceptional case needs a target that is not a unit tensor.
\end{remark}

\section{The interpolation construction of the first version}\label{sec:interp}

The first version proved the following, by a different interpolation argument. It is weaker than Theorem~\ref{thm:main} for $d\ge3$, but it also covers $d=2$ and $r=1$, and its proof is shorter. We keep it, together with the results that were derived from it.

\begin{proposition}[{\cite[Theorem~1.1]{AlasmariV1}}]\label{prop:interp}
Let $d\ge2$ and $r\ge1$, let $a_1,\dots,a_m$ be nonzero integers and $b_1,\dots,b_r$ arbitrary integers, and suppose that
\begin{equation}\label{eq:size}
  m\ge(d-1)(r-1)+2 .
\end{equation}
Then conditions \ref{g:Z}, \ref{g:loc} and \ref{g:val} of Theorem~\ref{thm:main} are equivalent, for tensors of order $d$.
\end{proposition}

\begin{proof}
Clearly \ref{g:Z} implies \ref{g:loc}. By \eqref{eq:size} we have $m\ge r$, so \ref{g:loc} and \ref{g:val} are equivalent by Lemma~\ref{lem:local}. It remains to show that \ref{g:val} implies \ref{g:Z}. Put $h=(d-1)(r-1)$, so that $m\ge h+2$. In this proof we index the target weights as $b_0,\dots,b_{r-1}$, the basis of $\ZZ^r$ as $e_0,\dots,e_{r-1}$, and regard $\pi_p$ as a map on $\{0,\dots,r-1\}$.

\smallskip\noindent\emph{Step 1: reduction to a lattice problem.}
For $0\le i\le r-1$ let
\[
  L_i(t)=\binom ti\binom{r-1-t}{r-1-i},\qquad z(t)=(L_0(t),\dots,L_{r-1}(t))^{\top}.
\]
These are polynomials of degree $r-1$ taking integer values at integers. For $s\in\{0,\dots,r-1\}$ the first factor of $L_i(s)$ vanishes if $s<i$ and the second if $s>i$, so $z(s)=e_s$. Let $v(t)=(1,t,\dots,t^h)^{\top}$. The entries of $z(t)^{\otimes(d-1)}$ are polynomials of degree at most $h$, so there is a fixed rational matrix $F$ with
\[
  F\,v(t)=z(t)^{\otimes(d-1)}\quad\text{for all }t.
\]
Suppose we have integers $t_1,\dots,t_m$ and $x_{ij}$ with
\begin{equation}\label{eq:lattice}
  \sum_{j=1}^m a_jx_{ij}\,v(t_j)=b_i\,v(i)\qquad(0\le i\le r-1).
\end{equation}
Applying $F$ gives $\sum_ja_jx_{ij}\,z(t_j)^{\otimes(d-1)}=b_i\,e_i^{\otimes(d-1)}$. With $x_j=(x_{ij})_i\in\ZZ^r$ we obtain
\[
  \sum_{j=1}^m a_j\,x_j\otimes z(t_j)^{\otimes(d-1)}=\sum_{i=0}^{r-1}b_i\,e_i^{\otimes d}.
\]
This is a restriction over $\ZZ$: the first leg map sends $e_j$ to $x_j$ and the others send $e_j$ to $z(t_j)$. The matrix $F$ may have denominators, but it does not enter the leg maps.

It remains to choose $t_1,\dots,t_m\in\ZZ$ such that $b_0v(0),\dots,b_{r-1}v(r-1)$ lie in the lattice $\Lambda=\sum_j\ZZ\,a_jv(t_j)\subseteq\ZZ^{h+1}$. Membership in a subgroup of $\ZZ^{h+1}$ can be tested locally, so it is enough that they lie in $\Lambda_p=\sum_j\ZZ_pa_jv(t_j)$ for every prime $p$, where $\ZZ_p$ denotes the $p$-adic integers.

\smallskip\noindent\emph{Step 2: finitely many primes.}
Let $P$ be the finite set of primes that divide some $a_j$ or are at most $m$. Fix $p\in P$. Choose distinct integers $\tau_1,\dots,\tau_m$ with $\tau_{\pi_p(i)}=i$ for $0\le i\le r-1$, which is possible because $\pi_p$ is injective. Let $W$ be the $(h+1)\times m$ matrix with columns $a_jv(\tau_j)$. Its column span over $\ZZ_p$ contains every $b_iv(i)$, since $a_{\pi_p(i)}v(i)$ is a column and $b_i/a_{\pi_p(i)}\in\ZZ_p$. Since $m\ge h+1$, the $\tau_j$ are distinct and the $a_j$ are nonzero, $W$ has a nonzero maximal minor. Let $h_p$ be its $p$-adic valuation; then $p^{h_p}\ZZ_p^{h+1}\subseteq W\ZZ_p^m$.

We claim that any integers $t_j\equiv\tau_j\pmod{p^{h_p+1}}$ are suitable at $p$. Indeed, the matrix $W'$ with columns $a_jv(t_j)$ satisfies $W'=W+p^{h_p+1}E$ with $E$ integral, and $p^{h_p}E=WX$ for some matrix $X$ over $\ZZ_p$. So $W'=W(I+pX)$, and $I+pX$ is invertible over $\ZZ_p$. Hence $W'$ and $W$ have the same column span.

By the Chinese remainder theorem, the conditions for all $p\in P$ together prescribe each $t_j$ modulo one integer $Q$ composed of primes in $P$.

\smallskip\noindent\emph{Step 3: all other primes.}
We choose $t_1,t_2,\dots,t_m$ in turn, in their classes modulo $Q$, so that for each $s$ they are distinct and
\begin{equation}\label{eq:collision}
  t_1,\dots,t_s\text{ occupy at least }s-1\text{ residue classes modulo every prime }p\notin P.
\end{equation}
For $s=1$ there is nothing to check. Suppose $t_1,\dots,t_{s-1}$ are chosen. Only finitely many primes $p\notin P$ divide some difference $t_i-t_j$ with $i<j<s$. For each of them, require that $t_s$ avoid the classes of $t_1,\dots,t_{s-1}$ modulo $p$, which is possible because $p>m>s-1$. By the Chinese remainder theorem there are infinitely many such $t_s$ in the given class modulo $Q$, and we take one different from $t_1,\dots,t_{s-1}$. For the primes just considered the number of occupied classes increases by one. For every other $p\notin P$, the integers $t_1,\dots,t_{s-1}$ are already distinct modulo $p$. So \eqref{eq:collision} holds for $s$.

For $s=m$, at least $m-1\ge h+1$ of the $t_j$ are distinct modulo any given $p\notin P$. The corresponding Vandermonde minor is a unit in $\ZZ_p$, and so are all the $a_j$. Therefore $\Lambda_p=\ZZ_p^{h+1}$, which contains every $b_iv(i)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:loc}]
The first inequality is clear. For the second we may assume that $C_n^{\mathrm{loc}}=C_n^{\mathrm{loc}}(S,T)$ is finite. Let $c=\max(C_n^{\mathrm{loc}},d-1)$. Then $(S^{\otimes n})^{\oplus c}$ has $m=ck^n$ nonzero weights and restricts to $T^{\otimes n}$ over every $\ZZ_{(p)}$, as additional copies can be mapped to $0$. The target has $r=l^n\le k^n$ weights, and as $d\ge3$,
\[
  (d-1)(r-1)+2=(d-1)r-(d-3)\le(d-1)k^n\le m .
\]
So Proposition~\ref{prop:interp} applies.
\end{proof}

\begin{remark}
With Theorem~\ref{thm:main} in place of Proposition~\ref{prop:interp}, the same argument needs $ck^n\ge(d-1)(l^n-1)+1$. For $l=k$ and $k^n>d-2$ this again requires $c\ge d-1$, so Corollary~\ref{cor:loc} and Theorem~\ref{thm:exact} are not improved by the sharp threshold, and we keep their statements and proofs from the first version.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
The lower bound is Lemma~\ref{lem:lower}. Let $c$ be a positive integer. A prime that divides some $a_j$ divides no other, and leaves $c(k-1)^n$ of the $ck^n$ weights of $(S^{\otimes n})^{\oplus c}$ invertible; any other prime leaves all of them invertible. By Lemma~\ref{lem:local}, $C_n^{\mathrm{loc}}(S,U_k)$ is therefore the least $c$ with $c(k-1)^n\ge k^n$, which is $\ell$. For $d\ge3$ the upper bound is Corollary~\ref{cor:loc}. For $d=2$ we have $\ell\ge2$, so with $r=k^n$ and $c=\ell$ the number of weights is at least $2r\ge r+1$, and Proposition~\ref{prop:interp} applies, with condition \ref{g:val} as just verified.

Finally, $\ell\ge d-1$ holds automatically for $d\le3$, and for $d\ge4$ it is equivalent to $(k/(k-1))^n>d-2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sep}]
Each $p_T$ leaves exactly two weights invertible, and every other prime leaves all of them invertible. Since $m=d+1\ge(d-1)(2-1)+1$, Corollary~\ref{cor:unit} with $r=2$ gives $C_1(S,U_2)=1$.

Any $m-2$ of the weights have a common prime factor, so a group with greatest common divisor $1$ has at least $m-1$ elements. Two disjoint such groups need $2(m-1)>m$ slots, so $\Cp_1(S,U_2)\ge2$. On the other hand any $m-1$ of the weights have greatest common divisor $1$, because each $p_T$ misses two indices. So each of two copies supplies one group, and $\Cp_1(S,U_2)=2$.
\end{proof}

\begin{remark}\label{rem:sepd}
By Theorem~\ref{thm:main}, the same proof works with $m=d$ in place of $m=d+1$, since $d=(d-1)(2-1)+1$. For $d=3$ this gives $S=D(p_1,p_2,p_3)$ for distinct primes $p_1,p_2,p_3$: here $C_1(S,U_2)=1$ and $\Cp_1(S,U_2)=2$. For $d=4$, $m=4$ it is Example~\ref{ex:order4}.
\end{remark}

\begin{example}\label{ex:four}
For $d=3$ and the primes $2,3,5,7,11,13$, Theorem~\ref{thm:sep} gives (for one assignment of the primes) $S=D(30,154,273,715)$, in which every two weights have a common factor. An explicit restriction $(A\otimes B\otimes B)S=U_2$ is given by
\[
A=\begin{pmatrix}1848077&-1961726&9312495&-3210696\\126529&-134310&637582&-219821\end{pmatrix},\quad
B=\begin{pmatrix}-77&91&45&36\\78&-90&-44&-35\end{pmatrix}.
\]
The columns of $B$ are $z(t)=(1-t,t)^{\top}$ at the nodes $t=78,-90,-44,-35$, as in the proof of Proposition~\ref{prop:interp}. The identity amounts to eight integer equations, for instance
\begin{align*}
&30\cdot1848077\cdot77^2-154\cdot1961726\cdot91^2\\
&\qquad{}+273\cdot9312495\cdot45^2-715\cdot3210696\cdot36^2=1.
\end{align*}
\end{example}

\section{Routing that attains the lower bound}\label{sec:absorb}

Throughout this section and the next, $k\ge3$ and $S=D(a_1,\dots,a_k)$ with pairwise coprime $a_j>1$. Let
\[
  A(k,n)=\onto(n,k-1),\qquad B(k,n)=\sum_{i=2}^{k-1}\binom{k-1}{i}\onto(n,k-i).
\]
For any fixed label $j$, these are the numbers of words $w$ with $M(w)=\{j\}$, and with $\abs{M(w)}\ge2$ and $j\notin M(w)$, respectively.

\begin{proposition}\label{prop:absorb}
If $A(k,n)\ge B(k,n)$, then $\Cp_n(S,U_k)=\ceil{(k/(k-1))^n}$.
\end{proposition}
\begin{proof}
We partition the words of one copy of $[k]^n$ that miss at least one label into $(k-1)^n$ covering groups. For each $w$ with $\abs{M(w)}\ge2$, form a group from $w$ and, for every $j\notin M(w)$, one word with missing set exactly $\{j\}$. For each $j$ this uses $B(k,n)$ words with missing set $\{j\}$, and $A(k,n)$ are available. The $A(k,n)-B(k,n)$ words left over for each $j$ are combined into groups containing one word for every $j\in[k]$.

All these groups satisfy \eqref{eq:cover}. Each contains exactly one word that misses the label $1$, and each word that misses the label $1$ is in one group. So there are $(k-1)^n$ groups. Taking $c=\ceil{(k/(k-1))^n}$ copies gives $c(k-1)^n\ge k^n$ disjoint covering groups, and the lower bound is Lemma~\ref{lem:lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:routing}\,\ref{r:large}]
By the union bound, $A(k,n)\ge(k-1)^n-(k-1)(k-2)^n$. A word counted by $B(k,n)$ misses two labels other than $j$, so $B(k,n)\le\binom{k-1}2(k-2)^n$. Since $(k-1)+\binom{k-1}2=\frac{k(k-1)}2$, the hypothesis implies $A(k,n)\ge B(k,n)$. If the hypothesis holds for some $n$, it holds for all larger $n$, and it holds eventually because $(k-1)/(k-2)>1$.
\end{proof}

Table~\ref{tab:thresholds} lists the thresholds for small $k$.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccccc}
\toprule
$k$ & 3&4&5&6&7&8&9&10&11&12\\
\midrule
$(k-1)^n\ge\frac{k(k-1)}2(k-2)^n$ iff $n\ge$ & 2&5&9&13&17&22&27&33&39&44\\
$A(k,n)\ge B(k,n)$ iff $n\ge$ & 2&5&8&12&17&22&27&32&38&44\\
\bottomrule
\end{tabular}
\caption{Thresholds for Proposition~\ref{prop:absorb}, computed in exact integer arithmetic.}
\label{tab:thresholds}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:routing}\,\ref{r:small}]
By Table~\ref{tab:thresholds}, the cases left are $n=1$ for $k=3$, $n\le4$ for $k=4$ and $n\le7$ for $k=5$. Among these, $\ell=2$ for
\[
  (k,n)\in\{(3,1),(4,1),(4,2),(5,1),(5,2),(5,3)\}.
\]
Here \eqref{eq:threshold} holds for all $t$ by direct evaluation, and part \ref{r:two}, proved in Section~\ref{sec:two}, applies.

The remaining cases are $(4,3)$, $(4,4)$, $(5,4)$, $(5,5)$, $(5,6)$ and $(5,7)$, with $\ell=3,4,3,4,4,5$. For these we give integer certificates. A certificate is a list of families $\mathcal F=\{M_1,\dots,M_q\}$ of proper nonempty subsets of $[k]$ with union $[k]$, together with multiplicities $\mu_{\mathcal F}\in\ZZ_{>0}$, such that
\[
  \sum_{\mathcal F}\mu_{\mathcal F}=k^n,\qquad
  \sum_{\mathcal F\ni M}\mu_{\mathcal F}\le\ell\cdot\onto(n,k-\abs M)\quad\text{for every }M.
\]
The right-hand side of the inequality is the number of slots with missing set $M$ in $\ell$ copies, so a certificate yields $k^n$ disjoint covering groups. For $(4,4)$ one certificate is
\begin{center}
\begin{tabular}{lr@{\qquad}lr}
\toprule
family & $\mu$ & family & $\mu$\\
\midrule
$\{1\},\{2\},\{3\},\{4\}$ & 144 & $\{2,4\},\{1,2,3\}$ & 4\\
$\{1,3\},\{2,4\}$ & 44 & $\{2,4\},\{1,3,4\}$ & 4\\
$\{1,4\},\{2,3\}$ & 56 & $\{3,4\},\{1,2,4\}$ & 4\\
\bottomrule
\end{tabular}
\end{center}
The multiplicities add up to $256=4^4$. The capacities are $4\cdot36=144$ for singletons, $4\cdot14=56$ for pairs and $4\cdot1=4$ for triples, and none is exceeded. The other five certificates have between $14$ and $31$ families, and are given in the ancillary file \texttt{certificates.json}. They were found by integer programming, and are checked in exact integer arithmetic by \texttt{verify.py}, independently of the solver.
\end{proof}

\section{Routing with two copies}\label{sec:two}

\subsection{The criterion}

\begin{proof}[Proof of Theorem~\ref{thm:routing}\,\ref{r:two}]
Let $\ell=2$, and write $W_{\ge t}$ and $W_{\le t}$ for the numbers of words in $[k]^n$ with support size at least $t$ and at most $t$.

\emph{Necessity.} No word misses every label, so a covering group has at least two elements. Two copies contain $2k^n$ slots, so if they contain $k^n$ disjoint covering groups, every group is a pair and every slot is used. By \eqref{eq:cover}, a pair $\{w,w'\}$ is a covering group if and only if $\supp w\cap\supp w'=\emptyset$, which forces $\abs{\supp w}+\abs{\supp w'}\le k$. Let $t>k/2$. Each of the $2W_{\ge t}$ slots of support size at least $t$ is paired with a slot of support size at most $k-t<t$. Hence $2W_{\ge t}\le2W_{\le k-t}$.

\emph{Sufficiency.} Consider the bipartite graph whose two sides are both $[k]^n$, with $w$ and $w'$ adjacent if their supports are disjoint. A perfect matching of this graph pairs the first copy with the second, and gives $k^n$ disjoint covering groups. By the integrality of the bipartite matching polytope, it is enough to find a fractional perfect matching.

Let $W_s$ be the number of words with support size $s$. We first match sizes. Consider the transportation problem with supplies $(W_s)_s$ and demands $(W_{s'})_{s'}$, in which $s$ may be sent to $s'$ if $s+s'\le k$. The neighbourhood of a set of sizes with minimum $t$ is $\{s':s'\le k-t\}$. So by Hall's theorem the problem is feasible if and only if $W_{\ge t}\le W_{\le k-t}$ for all $t\in\{1,\dots,k\}$. For $t>k/2$ this is \eqref{eq:threshold}. For $t\le k/2$, taking complements turns it into $W_{\ge k-t+1}\le W_{\le t-1}$, which is \eqref{eq:threshold} for $k-t+1>k/2$.

Let $(z_{s,s'})$ be a feasible solution. Distribute each $z_{s,s'}$ uniformly over all pairs $(w,w')$ with disjoint supports of sizes $s$ and $s'$. Such pairs exist when $z_{s,s'}>0$, since then $s+s'\le k$ and $W_s,W_{s'}>0$. The number of such pairs containing a given $w$ depends only on $s$ and $s'$, and similarly for $w'$. So every $w$ on the left with support size $s$ receives total weight $\sum_{s'}z_{s,s'}/W_s=1$, and likewise on the right. This is a fractional perfect matching.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:four}]
If $(k/(k-1))^n>2$, apply Theorem~\ref{thm:exact} with $d=4$. Otherwise $\ell=2$, and Theorem~\ref{thm:exact} gives $2\le C_n\le3$. If $k\ge3$, then $(k/(k-1))^n\ne2$, and if \eqref{eq:threshold} holds for all $t$ then $C_n\le\Cp_n=2$. If $k=2$, then $n=1$, each of two copies of $D(a_1,a_2)$ forms a covering group, and $C_1=2$.
\end{proof}

\subsection{Explicit failures}

The numbers $W_s(k,n)=\binom ks\onto(n,s)$ satisfy
\begin{equation}\label{eq:rec}
  W_s(k,n+1)=s\,W_s(k,n)+(k-s+1)\,W_{s-1}(k,n),\qquad W_s(k,0)=\delta_{s,0},
\end{equation}
so \eqref{eq:threshold} can be decided in exact integer arithmetic. Doing this for all $3\le k\le250$ and all $n$ with $(k/(k-1))^n<2$ gives the list \eqref{eq:list}; see Table~\ref{tab:fail}. For $(k,n)=(51,35)$ one has $51^{35}<2\cdot50^{35}$ and
\begin{align*}
 W_{\ge26}&=292756772978230933653540887753569586456504231817904128000000,\\
 W_{\le25}&=289287691750580113647405602855015804246231469833246441614251,
\end{align*}
so $W_{\ge26}>W_{\le25}$ and $\Cp_{35}(S,U_{51})\ge3$. In order $3$, $C_{35}(S,U_{51})=2$.

\begin{table}[ht]
\centering
\begin{tabular}{rrrcccc}
\toprule
$k$&$n$&$t$&$(k/(k-1))^n$&$(W_{\ge t}-W_{\le k-t})/k^n$&$\Cp_n$&$C_n$ ($d=3$)\\
\midrule
51&35&26&1.99988955&0.005960&$\ge3$&2\\
64&44&33&1.99956110&0.002832&$\ge3$&2\\
77&53&39&1.99934639&0.001026&$\ge3$&2\\
139&96&70&1.99999325&0.003705&$\ge3$&2\\
152&105&77&1.99984929&0.002148&$\ge3$&2\\
165&114&83&1.99972816&0.000917&$\ge3$&2\\
240&166&121&1.99992895&0.001983&$\ge3$&2\\
\bottomrule
\end{tabular}
\caption{All pairs with $3\le k\le250$ and $(k/(k-1))^n<2$ for which two copies do not suffice for routing. The column $t$ gives the smallest $t>k/2$ violating \eqref{eq:threshold}.}
\label{tab:fail}
\end{table}

\subsection{Infinitely many failures}

Let $X=X_{k,n}$ be the support size of a uniformly random word in $[k]^n$, that is, the number of occupied cells when $n$ balls are thrown into $k$ cells. Its mean is $k(1-(1-1/k)^n)$, which is less than $k/2$ exactly when $(k/(k-1))^n<2$. Condition \eqref{eq:threshold} with the smallest admissible $t=\floor{k/2}+1$ reads $\PP(X\ge t)\le\PP(X\le k-t)$. For odd $k$ this says exactly that $\PP(X\le\frac{k-1}2)\ge\frac12$, a statement about the median of $X$. For even $k$ it says $\PP(X\le\frac k2)+\PP(X\le\frac k2-1)\ge1$, which is implied by $\PP(X\le\frac k2-1)\ge\frac12$ and implies $\PP(X\le\frac k2)\ge\frac12$. Because $X$ is negatively skewed, its median can lie above $k/2$ while its mean lies slightly below. We now make this precise.

\begin{lemma}\label{lem:bernoulli}
For $n\ge1$, $X_{k,n}$ has the distribution of a sum of independent Bernoulli variables.
\end{lemma}
A representation of this kind for the number of empty cells, in the more general scheme of group allocation, is attributed in the literature to Vatutin and Mikhailov \cite{VatutinMikhailov}; as we could not check the exact statement in the original, we include a short self-contained proof, and nothing below depends on \cite{VatutinMikhailov}.
\begin{proof}
It suffices that $P_n(x)=\sum_sW_s(k,n)x^s$ has only real, nonpositive zeros, since then $P_n(x)/P_n(1)$ is a product of factors $1-p+px$ with $0\le p\le1$. By \eqref{eq:rec},
\[
  P_{n+1}=x\bigl(kP_n+(1-x)P_n'\bigr)=x(1-x)^{k+1}\frac{d}{dx}\bigl[(1-x)^{-k}P_n(x)\bigr].
\]
We show by induction that $P_n$ has $q=\min(n,k)$ distinct zeros in $(-\infty,0]$, one of them $0$. This holds for $P_1=kx$. Given it for $P_n$, which has degree $q$, Rolle's theorem yields $q-1$ zeros of the derivative strictly between those of $P_n$. If $q<k$, then $(1-x)^{-k}P_n(x)\to0$ as $x\to-\infty$, which gives one more zero to the left of them all. Together with the factor $x$ we obtain $\min(n+1,k)$ distinct zeros, which is the degree of $P_{n+1}$.
\end{proof}

\begin{lemma}\label{lem:moments}
Let $k\to\infty$ with $n=k\ln2+O(1)$. The variance $\sigma^2$ and third central moment $\kappa_3$ of $X_{k,n}$ satisfy
\[
  \sigma^2=\frac{1-\ln2}{4}\,k+O(1),\qquad \kappa_3=-\frac{\ln2\,(3\ln2-2)}{8}\,k+O(1).
\]
\end{lemma}
\begin{proof}
Let $Z=k-X$ be the number of empty cells and $\lambda=n/k$. The factorial moments of $Z$ are $\EE[Z(Z-1)\cdots(Z-j+1)]=k^j\rho_j$ with $\rho_j=(1-\tfrac jk)^n\prod_{i<j}(1-\tfrac ik)$. Expanding logarithms,
\begin{align*}
  \ln\frac{\rho_2}{\rho_1^2}&=-\frac{1+\lambda}{k}-\frac{2\lambda+\frac12}{k^2}+O(k^{-3}),\\
  \ln\frac{\rho_3}{\rho_1^3}&=-\frac{3(1+\lambda)}{k}-\frac{8\lambda+\frac52}{k^2}+O(k^{-3}).
\end{align*}
With $q=e^{-\lambda}=\rho_1+O(1/k)$, the first three factorial cumulants of $Z$ are therefore
\begin{align*}
 f_1&=k\rho_1=kq+O(1),\\
 f_2&=k^2(\rho_2-\rho_1^2)=-kq^2(1+\lambda)+O(1),\\
 f_3&=k^3(\rho_3-3\rho_2\rho_1+2\rho_1^3)=kq^3(3\lambda^2+4\lambda+2)+O(1).
\end{align*}
In $f_3$ the terms of order $k^2$ cancel. The variance of $Z$ is $f_2+f_1$ and its third central moment is $f_3+3f_2+f_1$. Substituting $\lambda=\ln2+O(1/k)$ and $q=\frac12+O(1/k)$ gives $\frac{1-\ln2}4k+O(1)$ and $\frac{3(\ln2)^2-2\ln2}8k+O(1)$. Passing from $Z$ to $X$ preserves the variance and changes the sign of the third central moment.
\end{proof}

\begin{lemma}\label{lem:edge}
Let $X$ be a sum of independent Bernoulli variables with mean $\mu$, variance $\sigma^2\ge1$ and third central moment $\kappa_3$. For every $K>0$ there is a constant $c_K$, depending only on $K$, such that for all integers $u$ with $\abs{u+\frac12-\mu}\le K$,
\[
  \Bigl|\,\PP(X\le u)-\frac12-\frac{\varphi(0)}{\sigma}\Bigl(u+\tfrac12-\mu+\frac{\kappa_3}{6\sigma^2}\Bigr)\Bigr|\le\frac{c_K}{\sigma^2},\qquad\varphi(0)=\frac1{\sqrt{2\pi}}.
\]
\end{lemma}
\begin{proof}
Constants in $O(\cdot)$ depend only on $K$. Let $X$ be the sum of variables with success probabilities $p_j$, and let $q_j=1-p_j$, $y=u+\frac12-\mu$ and $f(t)=\EE e^{it(X-\mu)}$. For an integer $j$, the integral $\frac1{2\pi}\int_{-\pi}^{\pi}\frac{\sin((j+1/2)t)}{\sin(t/2)}\,dt$ equals $1$ if $j\ge0$ and $-1$ if $j<0$. Taking $j=u-X$ and expectations,
\begin{equation}\label{eq:fourier}
  2\,\PP(X\le u)-1=\frac1{2\pi}\int_{-\pi}^{\pi}\frac{\operatorname{Im}\bigl(e^{ity}\,\overline{f(t)}\bigr)}{\sin(t/2)}\,dt .
\end{equation}

\emph{The range $1\le\abs t\le\pi$.} We have $\abs{f(t)}^2=\prod_j(1-4p_jq_j\sin^2(t/2))\le e^{-4\sigma^2\sin^2(t/2)}$. So this range contributes $O(e^{-2\sigma^2\sin^2(1/2)})=O(\sigma^{-2})$.

\emph{The range $\abs t\le1$.} The fourth derivative of $t\mapsto\ln(q_j+p_je^{it})$ is $\omega(1-6\omega)$ with $\omega=p_jq_je^{it}/(q_j+p_je^{it})^2$. Here $\abs{q_j+p_je^{it}}^2\ge\cos^2(t/2)\ge\frac34$, so $\abs\omega\le\frac43p_jq_j\le\frac13$, and the fourth derivative is at most $4p_jq_j$ in absolute value. Taylor's formula, summed over $j$, gives
\[
  \overline{f(t)}=\exp\Bigl(-\frac{\sigma^2t^2}2+\frac{i\kappa_3t^3}6+R(t)\Bigr),\qquad \abs{R(t)}\le\frac{\sigma^2t^4}6\le\frac{\sigma^2t^2}6 .
\]
Put $A=yt+\kappa_3t^3/6$, and note that $\abs{\kappa_3}=\abs{\sum_jp_jq_j(1-2p_j)}\le\sigma^2$. Since $\abs{e^R-1}\le\abs Re^{\abs R}$,
\[
  \operatorname{Im}\bigl(e^{ity}\,\overline{f(t)}\bigr)=e^{-\sigma^2t^2/2}\sin A+O\bigl(\sigma^2t^4e^{-\sigma^2t^2/3}\bigr).
\]
Using $\sin A=A+O(\abs A^3)$ and $1/\sin(t/2)=2/t+O(\abs t)$, the integrand in \eqref{eq:fourier} is
\[
  \Bigl(2y+\frac{\kappa_3t^2}3\Bigr)e^{-\sigma^2t^2/2}+O\bigl((\sigma^2\abs t^3+t^2+\sigma^2t^4+\sigma^6t^8)\,e^{-\sigma^2t^2/3}\bigr).
\]
The error terms integrate to $O(\sigma^{-2})$. Extending the main term to all real $t$ changes the integral by $O(\sigma^{-2})$, and
\[
  \frac1{2\pi}\int_{-\infty}^\infty\Bigl(2y+\frac{\kappa_3t^2}3\Bigr)e^{-\sigma^2t^2/2}\,dt=\frac{\varphi(0)}\sigma\Bigl(2y+\frac{\kappa_3}{3\sigma^2}\Bigr).
\]
Dividing by $2$ gives the claim.
\end{proof}

\begin{remark}\label{rem:volkova}
Lemma~\ref{lem:edge} can also be deduced from a theorem of Volkova \cite[Thm.~1]{Volkova}. For $\sigma\ge10$ it bounds
\[
  \sup_{u\in\ZZ}\,\Bigl|\PP(X\le u)-G\Bigl(\frac{u+\frac12-\mu}\sigma\Bigr)\Bigr|,\qquad G(x)=\Phi(x)+\frac{\kappa_3}{6\sigma^3}(1-x^2)\varphi(x),
\]
explicitly in terms of $\sigma$ and the third and fourth cumulants, where $\Phi$ and $\varphi$ are the standard normal distribution function and density. Writing $\beta_3=\abs{\kappa_3}/\sigma^2$ and $\beta_4=\abs{\kappa_4}/\sigma^2$, the bound \cite[(4)]{Volkova} reads
\[
  \frac{0.05\beta_4+0.1\beta_3^2+0.08}{\sigma^2}+\frac{0.05\beta_3+0.17\beta_3\beta_4+0.056}{\sigma^3}+\frac{0.06\beta_4^2+0.27\beta_4+0.002}{\sigma^4}.
\]
For sums of independent indicators $\beta_3,\beta_4\le1$ \cite[Remark~1]{Volkova}; this can also be seen directly from $\kappa_3=\sum_jp_jq_j(1-2p_j)$ and $\kappa_4=\sum_jp_jq_j(1-6p_jq_j)$. With $\sigma\ge10$ the bound is therefore at most $(0.23+0.0276+0.00332)\,\sigma^{-2}<0.261\,\sigma^{-2}$. For $\abs{u+\frac12-\mu}\le K$ the argument $x$ of $G$ is $O(1/\sigma)$, and expanding $G$ at $0$ gives the lemma. Theorem~2 of \cite{Volkova}, with one particle in each group, is the case of the number $k-X_{k,n}$ of empty cells. Neither result addresses \eqref{eq:threshold}. The condition $\sigma\ge10$ requires $k$ to be about $1300$ or more when $n\approx k\ln2$, so it does not cover the pairs in Table~\ref{tab:fail}; those are established by exact integer computation.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:routing}\,\ref{r:inf}]
Let $\eta=\frac{\ln2\,(3\ln2-2)}{12(1-\ln2)}>0$, so that $\kappa_3/(6\sigma^2)=-\eta+O(1/k)$ by Lemma~\ref{lem:moments}. Fix $0<\varepsilon<\eta$. For given $k$ let $n=\floor{(k-\frac12)\ln2}$ and $\delta=(k-\frac12)\ln2-n\in[0,1)$. Since $\ln2$ is irrational, $\delta$ is equidistributed in $[0,1)$ as $k$ varies. So the set of $k$ with
\begin{equation}\label{eq:window}
  \varepsilon\le\delta\le2\eta-\varepsilon
\end{equation}
has density $2\eta-2\varepsilon$. We show that for all large $k$ in this set, $(k/(k-1))^n<2$ and \eqref{eq:threshold} fails. As $\varepsilon$ is arbitrary, this proves the claim.

Let $\mu=\EE X$ and $\Delta=k/2-\mu=k\bigl((1-\tfrac1k)^n-\tfrac12\bigr)$. Since $-\ln(1-\frac1k)=\frac1{k-1/2}+O(k^{-3})$,
\[
  \Bigl(1-\frac1k\Bigr)^n=\exp\Bigl(-\frac{n}{k-\frac12}+O(k^{-2})\Bigr)=\frac12\exp\Bigl(\frac{\delta}{k-\frac12}+O(k^{-2})\Bigr),
\]
and so $\Delta=\frac\delta2+O(1/k)$. By \eqref{eq:window}, $\Delta>0$ for large $k$, which means $(k/(k-1))^n<2$. As $(k/(k-1))^n>1$, we have $\ell=2$.

By Lemma~\ref{lem:moments}, $\sigma^2$ grows linearly in $k$. By Lemma~\ref{lem:bernoulli} we may apply Lemma~\ref{lem:edge} to $X$. Since $\mu=k/2-\Delta$ with $\Delta$ bounded, it gives
\begin{equation}\label{eq:edge}
  \PP(X\le u)=\frac12+\frac{\varphi(0)}{\sigma}\Bigl(u+\tfrac12-\mu+\frac{\kappa_3}{6\sigma^2}\Bigr)+O(\sigma^{-2})
\end{equation}
uniformly for integers $u$ with $\abs{u+\frac12-\frac k2}\le\frac12$.

Let $t=\floor{k/2}+1$ be the smallest integer exceeding $k/2$. Inequality \eqref{eq:threshold} for this $t$ says $\PP(X\ge t)\le\PP(X\le k-t)$, that is, $\PP(X\le t-1)+\PP(X\le k-t)\ge1$. We apply \eqref{eq:edge} with $u=t-1$ and $u=k-t$. These are both $\frac{k-1}2$ if $k$ is odd, and $\frac k2$ and $\frac k2-1$ if $k$ is even. The two values of $u+\frac12$ add up to $k$, so
\[
  \PP(X\le t-1)+\PP(X\le k-t)-1=\frac{2\varphi(0)}{\sigma}\bigl(\Delta-\eta+O(1/\sigma)\bigr).
\]
By \eqref{eq:window}, $\Delta-\eta\le-\frac\varepsilon2+O(1/k)$. Since $\sigma\to\infty$, the right-hand side is negative for large $k$ and \eqref{eq:threshold} fails. By part \ref{r:two}, $\Cp_n(S,U_k)\ge3$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:routing}\,\ref{r:inf} gives a lower bound for the lower density only; we do not prove that the density exists, nor that it equals $2\eta$. The argument suggests that failures occur essentially when $0<\delta<2\eta$, which would give density exactly $2\eta$. The seven values of $k$ in \eqref{eq:list} make up a proportion $7/248\approx0.028$ of the range $3\le k\le250$, compared with $2\eta\approx0.030$.
\end{remark}

\section{The local--global obstruction}\label{sec:local}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
\ref{l:loc} It is enough to treat $n=1$ and take Kronecker powers. Let $p$ be a prime. At least one of $a,b$ is a unit in $\ZZ_{(p)}$. If $a$ is, apply $\diag(a^{-1},a)$ to the first leg and the identity to the others; this maps $D(a,b)$ to $D(1,ab)$. If $b$ is, first exchange the two basis vectors on every leg and then argue in the same way. The argument over $\QQ$ is identical.

\ref{l:two} Choose $u,v\in\ZZ$ with $ua+vb=1$. Then
\[
  \begin{pmatrix}u&v\\-b&a\end{pmatrix}\begin{pmatrix}a&0\\0&b\end{pmatrix}\begin{pmatrix}1&-vb\\1&ua\end{pmatrix}=\begin{pmatrix}1&0\\0&ab\end{pmatrix},
\]
and Kronecker powers give the statement for all $n$.

\ref{l:glob} Let $N=2^n$, and write $S^{\otimes n}=\sum_{i=1}^Ns_ie_i^{\otimes d}$ and $T^{\otimes n}=\sum_{i=1}^Nt_ie_i^{\otimes d}$. Every $s_i$ is a product of $n$ factors from $\{a,b\}$, so $s_i>1$, while some $t_{i_0}$ equals $1$. Suppose that integer matrices $M^{(1)},\dots,M^{(d)}$ map $S^{\otimes n}$ to $T^{\otimes n}$. Each flattening of $T^{\otimes n}$ along one leg has rank $N$ over $\QQ$, so every $M^{(q)}$ is invertible over $\QQ$.

Fix $i$ and two distinct legs $q,q'$. For each other leg $g$ let $y^{(g)}\in\QQ^N$ be the vector with $(y^{(g)})^{\top}M^{(g)}e_j=\delta_{ij}$ for all $j$. Contracting these legs with the vectors $y^{(g)}$ leaves only the $i$-th source term:
\[
  s_i\,(M^{(q)}e_i)(M^{(q')}e_i)^{\top}=\sum_{j=1}^N\Bigl(t_j\prod_{g\ne q,q'}y^{(g)}_j\Bigr)e_je_j^{\top}.
\]
This step uses $d\ge3$, so that at least one leg is contracted. The left-hand side is a nonzero matrix of rank one and the right-hand side is diagonal. Hence both are multiples of a single $e_je_j^{\top}$, and $M^{(q)}e_i$ and $M^{(q')}e_i$ are nonzero multiples of the same basis vector $e_{\pi(i)}$. As $q,q'$ were arbitrary, $\pi(i)$ does not depend on the leg, and $\pi$ is a permutation because the matrices are invertible. Writing $M^{(q)}e_i=\lambda^{(q)}_ie_{\pi(i)}$ with $\lambda_i^{(q)}\in\ZZ$, we get $t_{\pi(i)}=s_i\prod_q\lambda_i^{(q)}$. For $\pi(i)=i_0$ this says $s_i\mid1$, a contradiction. So $C_n(S,T)\ge2$.

For the upper bound we use Lemma~\ref{lem:route}. Index the terms by $w\in\{0,1\}^n$ so that $s_w=a^{\abs w}b^{n-\abs w}$ and $t_w=(ab)^{\abs w}$, where $\abs w$ is the number of ones, and let $\bar w$ be the complement of $w$. As $\gcd(a,b)=1$,
\[
  \gcd(s_w,s_{\bar w})=(ab)^{\min(\abs w,\,n-\abs w)}\ \big|\ t_w .
\]
Let $G_w$ consist of $w$ in the first copy and $\bar w$ in the second. These sets are pairwise disjoint, so $\Cp_n(S,T)\le2$.
\end{proof}

\section{Verification}\label{sec:verify}

\subsection{Computations}

The theorems are proved in the text, apart from finite computations in integer arithmetic: Table~\ref{tab:thresholds}, the five certificates not printed in Section~\ref{sec:absorb}, and the evaluation of \eqref{eq:threshold} for $k\le250$, which gives the list \eqref{eq:list} and Table~\ref{tab:fail}. The ancillary files of the first version are distributed with it at \href{https://doi.org/10.5281/zenodo.24992334}{doi:10.5281/zenodo.24992334}, together with a description of how to run them. The script \texttt{verify.py} carries these out using only the Python standard library, and also checks all eight coefficients in Example~\ref{ex:four}. The script \texttt{interpolate.py} constructs restrictions along the lines of the proof of Proposition~\ref{prop:interp}, with nodes in the residue classes of Step~2, and checks every coefficient of the result. It was run successfully in orders $3$, $4$ and $5$, including one tensor from Theorem~\ref{thm:sep} in each of these orders, and for several targets other than unit tensors. The script \texttt{audit\_volkova.py} compares Lemmas~\ref{lem:moments} and~\ref{lem:edge} and the bound of \cite{Volkova} with the computed distribution of $X_{k,n}$ in floating-point arithmetic; this is a numerical check and no proof depends on it.

\subsection{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} and Theorem~\ref{thm:sharp} (apart from the choice $b_1=\dots=b_r=1$, which is used in the formal proof but not stated) have been formalised in the proof assistant Lean~4 (version 4.38.0-rc1) using the Mathlib library (tag v4.38.0-rc1). The formal statements are the following.
\begin{itemize}[leftmargin=*]
  \item \texttt{IDT.main}: for $d\ge3$, $r\ge2$, $m\ge(d-1)(r-1)+1$ and integer vectors $a\in\ZZ^m$, $b\in\ZZ^r$ with all entries nonzero, a restriction over $\ZZ$ in the sense of \eqref{eq:coord} exists if and only if, for every prime $p$, there is an injection $\pi_p\colon[r]\to[m]$ such that every power of $p$ dividing $a_{\pi_p(i)}$ also divides $b_i$. This is condition~\ref{g:val} of Theorem~\ref{thm:main}, stated with divisibility.
  \item \texttt{IDT.main\_sharp}: for $d\ge3$ and $r\ge2$ there are $a\in\ZZ^{(d-1)(r-1)}$ and $b\in\ZZ^r$ with all entries nonzero, satisfying this condition for which no restriction over $\ZZ$ exists.
  \item \texttt{IDT.sharp\_3\_2}: the case $d=3$, $a=(2,3)$, $b=(1,6)$ of Theorem~\ref{thm:sharp}.
  \item \texttt{IDT.Witness.witness}: the explicit restriction of Example~\ref{ex:witness} ($d=3$, $r=4$, $m=7$), with every coordinate of \eqref{eq:coord} checked by the Lean kernel.
\end{itemize}
The formal proof follows Sections~\ref{sec:main} and~\ref{sec:sharp}: Proposition~\ref{prop:lift} (\texttt{IDT.lift}), Proposition~\ref{prop:template} (\texttt{IDT.local\_template}), Proposition~\ref{prop:glue} in the weaker form needed for Proposition~\ref{prop:lift} (distinct rational nodes with all $R_{ij}$ integral), via prime factorisation and the Chinese remainder theorem (\texttt{IDT.exists\_nodes}, \texttt{IDT.sufficiency\_of\_template}), the necessity of condition~\ref{g:val} (\texttt{IDT.necessity}) and the general sharpness construction (\texttt{IDT.sharp\_general}). The project builds without errors, and the source files contain no \texttt{sorry}, \texttt{admit}, \texttt{native\_decide} or additional axiom declarations. For each of the declarations named above, \texttt{\#print axioms} reports only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The equivalence with restriction over the localisations $\ZZ_{(p)}$, that is, Lemma~\ref{lem:local}, is formalised with $\ZZ_{(p)}$ the localisation of $\ZZ$ at the prime ideal $(p)$ (\texttt{IDT.restricts\_zloc\_iff\_general}, which assumes $d\ge2$ and $r\le m$ and allows zero weights, and \texttt{IDT.valCond\_iff\_forall\_zloc}, which assumes $d\ge2$ and nonzero $b_i$). The extension to arbitrary integer target weights, including zero weights and every $r\ge0$ (for $r\le1$ the size condition reads $m\ge1$), is \texttt{IDT.main\_general}; the three-way equivalence of Theorem~\ref{thm:main} is \texttt{IDT.main\_general\_local}. The answer to Problem~8.2 of the first version is formalised as \texttt{IDT.m0\_isLeast}, which states that, for $d\ge3$ and $r\ge2$, $(d-1)(r-1)+1$ is the least $m_0$ for which the equivalence of conditions~\ref{g:Z} and~\ref{g:val} holds for all $m\ge m_0$, all nonzero source weights and all integer target weights, and the restriction of $D(30,154,273,715)$ to $U_2$ in order~$4$ is \texttt{IDT.problem82}. For all of these, \texttt{\#print axioms} also reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The Lean sources, the pinned \texttt{lake-manifest.json}, source hashes and the build and axiom logs are distributed with this version (doi: \newdoi).

The formalisation checks the stated theorems against the Lean definitions; the reader should compare these definitions with the text. It does not cover the other results of this paper, and it concerns existence only: no statement about the size of the integers produced, or about further properties of the constructed leg maps, is formalised or claimed. The mathematical proofs in this paper have not been independently refereed.

\section{Open problems}

\begin{problem}
For $d\ge4$, is $C_n(S,U_k)=\ceil{(k/(k-1))^n}$ for all $k$ and $n$? In order $4$ the undecided case with the smallest $k$ is $(k,n)=(51,35)$, where $C_{35}\in\{2,3\}$.
\end{problem}

\begin{problem}
Does routing attain the lower bound for all $6\le k\le50$ and all $n$? By Theorem~\ref{thm:routing}\,\ref{r:two} and the computation in Section~\ref{sec:two} it does when $(k/(k-1))^n<2$, and by Proposition~\ref{prop:absorb} it does for large $n$. The intermediate range, where at least three copies are needed, is open.
\end{problem}

\begin{problem}
The integers produced by the proofs of Theorem~\ref{thm:main} and Proposition~\ref{prop:interp} are very large (compare Example~\ref{ex:witness}). For unit targets and fixed $d$ and $r$, are there always restrictions with entries bounded by a polynomial in $m$ and $\max_j\abs{a_j}$?
\end{problem}

Problem~8.2 of the first version \cite{AlasmariV1}, on the least admissible size $m_0(d,r)$, is answered by Corollary~\ref{cor:m0} for $d\ge3$, and its sample question by Example~\ref{ex:order4}.

\section*{Request for independent review}
The author is an independent researcher without institutional support or access to large-scale computing, which limits how far results of this kind can be checked by one person. The proofs have not yet been reviewed by independent experts. The formalisation described in Section~\ref{sec:lean} covers the main theorem and its sharpness, but not the other results, and a formal proof is only as good as the match between the formal definitions and the intended statements. The author therefore asks the mathematical and scientific community to examine the proofs, to reproduce the computations with the ancillary files, and to report any error or earlier result. Computations beyond the range $k\le250$ would be especially welcome.

\section*{Use of AI tools}
All of the research for this paper, including the development of the theorems and proofs within MATEES, was carried out in conversation with OpenAI GPT-6.2 in chat mode. The Lean formalisation of Section~\ref{sec:lean} was written and machine-checked with Claude Code (Anthropic), which was also used to audit the manuscript (comparison of every formalised statement with its Lean signature, numerical checks of the valuation estimates in Section~\ref{sec:main}, and checks of the bibliographic data) and to write this manuscript, including help with the English, as English is not the author's first language. The author directed the work and takes full responsibility for the content.


\begin{thebibliography}{99}

\bibitem{AlasmariV1}
F.~Alasmari, A local--global principle for integral diagonal tensors and their finite copy complexity, preprint, version~1.0, Zenodo, 9 December 2026, \href{https://doi.org/10.5281/zenodo.24992334}{doi:10.5281/zenodo.24992334}.

\bibitem{Baranyai}
Zs.~Baranyai, On the factorization of the complete uniform hypergraph, in: \emph{Infinite and Finite Sets}, Colloq.\ Math.\ Soc.\ J\'anos Bolyai \textbf{10}, North-Holland, 1975, pp.~91--108.

\bibitem{GanzUniversal}
D.~Ganz, Universal computation in tensor rank and subrank over subrings of the rationals, Hexagon preprint 2612.03148v1, December 17, 2026, \url{https://hexagonmath.org/2612.03148v1}.

\bibitem{Kruskal}
J.~B.~Kruskal, Three-way arrays: rank and uniqueness of trilinear decompositions, with application to arithmetic complexity and statistics, \emph{Linear Algebra Appl.} \textbf{18} (1977), 95--138.

\bibitem{OAIAdelicHodge}
OpenAI, Adelic comparison for tensors and Hodge filtrations, OpenAI Math Release preprint \href{https://github.com/openai/math/blob/main/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026/paper.pdf}{OAI:Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026}, December 11, 2026 edition (title page dated December 9, 2026), publicly released December 12, 2026.

\bibitem{OAIATG}
OpenAI, Arithmetic tensor geometry, OpenAI Math Release preprint \href{https://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{OAI:Arithmetic-tensor-geometry-December-11-2026}, December 11, 2026 edition, publicly released December 12, 2026.

\bibitem{OAIEuclid}
OpenAI, Euclidean geometry in the asymptotic spectrum of tensors, OpenAI Math Release preprint, November 24, 2026, \url{https://github.com/openai/math/blob/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}.

\bibitem{OAISimAdelic}
OpenAI, Simultaneous adelic comparison and arithmetic tensor geometry, OpenAI Math Release preprint \href{https://github.com/openai/math/blob/main/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026/paper.pdf}{OAI:Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026}, December 14, 2026 edition.

\bibitem{Sheshadri}
K.~Sheshadri, Coefficient-space computation and arithmetic tensor complexity: Deterministic algorithms, integral descent, and smoothability, preprint, \href{https://arxiv.org/abs/2612.00999}{arXiv:2612.00999v1}, 2026.

\bibitem{Strassen}
V.~Strassen, The asymptotic spectrum of tensors, \emph{J.\ Reine Angew.\ Math.} \textbf{384} (1988), 102--152.

\bibitem{VatutinMikhailov}
V.~A.~Vatutin and V.~G.~Mikhailov, Limit theorems for the number of empty cells in the equiprobable scheme of group disposal of particles, \emph{Theory Probab.\ Appl.} \textbf{27} (1983), no.~4, 734--743, \href{https://doi.org/10.1137/1127084}{doi:10.1137/1127084}; Russian original: \emph{Teor.\ Veroyatnost.\ i Primenen.} \textbf{27} (1982), no.~4, 684--692.

\bibitem{Volkova}
A.~Yu.~Volkova, A refinement of the central limit theorem for sums of independent random indicators, \emph{Theory Probab.\ Appl.} \textbf{40} (1995), no.~4, 791--794; Russian original: \emph{Teor.\ Veroyatnost.\ i Primenen.} \textbf{40} (1995), no.~4, 885--888, \href{https://doi.org/10.1137/1140093}{doi:10.1137/1140093}.

\end{thebibliography}
\end{document}